\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\e}{\mathrm e}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\newcommand{\prf}[1]{\hyperref[#1]{proof}}

\hypersetup{pdftitle={Rota's basis problem: transversal covers, failure loci and sharp exchange degrees},pdfauthor={Eren Ercan}}
\title[Covers and exchanges in Rota's problem]{Rota's basis problem: transversal covers, failure loci and sharp exchange degrees}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Given $n$ bases in a matroid of rank $n$, we cover all labelled entries by $n+O(\sqrt{n\log n})$ transversal bases, with multiplicity at most two. Any prescribed $n-O(\sqrt{n\log n})$ rows can be arranged in independent columns. For arrays of nonzero vectors in dimension $n$ we determine the components of the failure locus of codimension at most $5n^2/4$ for large $n$. The minimum codimension is $n^2-2n+2$. For transversal matroids of girth at least $g$, the sharp number of columns needed to connect rainbow partitions is $n-g+1$ for $n\ge13$ and $3\le g\le n-2$. We also determine the sharp generating degree of the rainbow basis ideal.
\end{abstract}
\maketitle
\tableofcontents
An array of bases gives three problems. How little repetition suffices to cover every entry? How large is the exceptional locus where an exact partition fails? Once an exact partition exists, how many columns must one move at once to reach another? We treat the labelled ground set throughout. The first problem allows a repeated label, the second studies zero sets of determinant products, and the third keeps the multiplicity of each label fixed.
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{I. Transversal covers and prescribed rows}}\begin{center}\large\bfseries I. Transversal covers and prescribed rows\end{center}\nopagebreak\label{partI}

\section{Introduction}
Write the bases as rows, with a distinct label on each occurrence.
Rota's basis conjecture~\cite{HR} asks for a permutation of each row making every column a basis.
A packing keeps full columns and may miss entries of every row.
We can also insist on keeping every entry of specified rows. In both
directions the loss can be bounded by a constant times $\sqrt{n\log n}$.
The corresponding covering problem asks for full columns whose union
contains every entry. At the same scale of excess one can arrange that
an entry used twice has its two uses in different packings.

The first covering argument partitions the entries into
$n+s$ independent partial transversals. Each row has $s$ blanks. The decisive issue
is how to fill the blanks. An entry of a row stays on the lists for only
$O(s^2/n)$ of its $s$ blanks in our construction, while each blank has
about $s$ possible entries. This difference permits many disjoint
completions of the same partial transversals.

\setcounter{tocdepth}{1}

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject} & \textbf{Result and proof, with $L=\sqrt{n\log n}$}\\
\midrule
Covering & $n+O(L)$ bases, multiplicities in $\{1,2\}$, with $\lfloor(1-\varepsilon)n/s\rfloor$ disjoint choices at excess $s$. Theorem~\ref{th:cover}, \prf{sec:cover}.\\
Packing inside a cover & Two packings cover all entries, one of size $n-O(L)$ and the other of size $O(L)$. Theorem~\ref{th:both}, \prf{sec:both}.\\
Prescribed rows & All $n$ columns and every entry of $n-O(L)$ given rows. Theorem~\ref{th:rows}, \prf{sec:rows}.\\
Cyclic lists & Error below two on every interval of a list of length $\Omega(n^2/L)$. Theorem~\ref{th:interval}, \prf{sec:interval}.\\
Rounding & For $kn+a$ bases, counts in $\{k,k+1\}$ when $C_\varepsilon kL\le a\le (1-\varepsilon)n$. Theorem~\ref{th:round}.\\
Bases varying by cell & Distinct representatives under a bound on fractional usage. Theorem~\ref{th:local}, \prf{sec:local}.\\
Fixed entries & After contraction to rank $r$, any $r-O(r^{2/3}\log r)$ designated columns can be filled. Corollary~\ref{cor:frozen}, \prf{sec:local}.\\
Prescribed exceptions & Any sufficiently large set of $O(L)$ rows can contain all repetitions. Corollary~\ref{cor:square}, \prf{sec:square}.\\
Common packing & One packing extends both to a cover and to a square of permutations with every rank at least $n-O((n\log n)^{3/4})$. Theorem~\ref{th:joint} and Corollary~\ref{cor:retained}.\\
Edge colourings & Extension under arbitrary permutations of the colours. Corollary~\ref{cor:distort}.\\
Sampled rows & At width $q$ the loss is $O(n\sqrt{(\log n)/q})$, with deletions allowed after sampling. Theorem~\ref{th:mask}, \prf{sec:masks}.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Statements}
The rows $B_i$ are disjoint sets of $n$ occurrences. Equal elements in different
rows are represented by parallel copies. Each column $j$ comes with a rank-$n$
matroid $M_j$ in which every $B_i$ is a basis. A transversal uses one occurrence
from every row, and independence is always tested in the target column.
Disjointness refers to occurrences. Constants are absolute unless indicated,
and the results hold for all sufficiently large $n$. Put $L=\sqrt{n\log n}$.

\begin{maintheorem}\label{index:maintheorem-5001}\label{th:cover}
Fix $0<\varepsilon<1$. Let $s=\lceil C L\rceil$ for $C$ sufficiently large in terms of $\varepsilon$.
For $n$ rows and $n+s$ columns there is a cover by transversal bases using
each occurrence once or twice. In fact the occurrences partition into
independent partial transversals $I_j$ with
\[
 n-s\le |I_j|\le n-s+O(\log n).
\]
For each $j$ there are $T=\lfloor(1-\varepsilon)n/s\rfloor$ sets $D_{j,a}$,
$1\le a\le T$, such that $I_j\cup D_{j,a}$ is a transversal basis.
All the sets $D_{j,a}$ over all pairs $(j,a)$ are pairwise disjoint.
\end{maintheorem}

Thus one can choose the completion separately in every column. For example,
if a nonnegative cost is charged on the second use of each occurrence, taking
a cheapest completion in each column costs at most $1/T$ of the sum of the
costs. There are precisely $s$ repetitions in each row. Deleting any $s$
columns leaves $n$ bases with at most $s$ omissions in each row.

\begin{maintheorem}\label{index:maintheorem-5002}\label{th:both}
There are integers $m=n-O(L)$, $m<n$, and $u=O(L)$ such that for any
$n$ rows and $m+u$ columns one can cover all the occurrences by transversal
bases with the first $m$ columns pairwise disjoint and the last $u$ columns
pairwise disjoint.
\end{maintheorem}

In particular a full square can have $n-O(L)$ disjoint columns, with each
occurrence used at most twice and at most $O(L)$ omissions per row. To see
this, append copies of a target and then discard the extra columns.
The two theorems impose different conditions on the same covering problem.
The first spreads the vacant positions quite evenly. The second leaves
the whole first packing intact.

\needspace{10\baselineskip}
\begin{maintheorem}\label{index:maintheorem-5003}\label{th:rows}
Any $t\le n-C L$ prescribed rows admit permutations into $n$ independent
columns. A randomized rule places each row on arrival, with failure
probability at most $n^{-10}$ for every fixed sequence.

More generally, for a catalogue of $M$ possible rows, arrivals may depend on
all previous placements and rows may recur. For
$t\le n-C\sqrt{n\log(nM)}$ the failure probability is at most $(nM)^{-10}$.
For a known finite catalogue there is also a deterministic winning strategy.
\end{maintheorem}

One can take the rows to be independent sets of size at most $n$ in the
targets. Truncate each target to rank at most $n$, adjoin private free
elements to fill each row, and truncate to rank $n$. Erasing the new elements
gives the assertion with empty cells. In particular permuting the remaining
rows arbitrarily after Theorem~\ref{th:rows} gives a square of permutations
with every column of rank at least $n-O(L)$.

\subsection{Relation to packing and covering}
Montgomery and Sauermann~\cite{MS} proved asymptotically tight packing and
covering for one matroid. Wu and Peng~\cite[Corollary~2]{WP} obtained
a covering excess $O(n^{2/3}(\log(2n))^{1/3})$ by colouring the intersection
of two matroids. Our smaller excess uses the given bases.
Mani and Mittal~\cite[Theorem~1]{MM} obtained $n-O(L)$ disjoint full
columns with prescribed targets. We use their weighted matching method.
Their construction has unused occurrences available at each main step.
In Theorem~\ref{th:rows} the matching must use every occurrence of the
current row. Section~\ref{sec:flow} controls the cost of this constraint.
Theorem~\ref{th:both} uses additional information from the construction
in~\cite{MM}. For the covering bound alone one may read Sections~\ref{sec:flow}
and~\ref{sec:rows}, Lemma~\ref{lem:rado} and the direct argument in
Section~\ref{sec:cover}. The local packing theorem is needed for the
number of disjoint completions.

\subsection{Where the repetitions go}
Append $s$ common coloops to each row and use Theorem~\ref{th:rows}
at width $N=n+s$. On erasing the coloops we have the partition $I_j$.
In a column with $h$ gaps, each missing row still offers a basis of size
$h$ in the contraction by $I_j$. Allocating each occurrence to a random
column out of all $N$ would leave fewer than one choice per gap on average.
We count only the gaps in which it is still live.
The number of such gaps is only $O(s^2/N)$, even for the most frequent
occurrence. Figure~\ref{fig:gaps} illustrates the two conditions behind
this estimate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.82cm,y=.72cm,font=\small]
\definecolor{sea}{RGB}{10,102,109}
\definecolor{wine}{RGB}{147,50,66}
\foreach \i in {1,...,12}{
 \node[font=\scriptsize] at (\i,.6){\i};
 \draw[black!18] (\i-.44,.18) rectangle (\i+.44,-2.58);
 \draw[black!18] (\i-.44,-.74)--(\i+.44,-.74) (\i-.44,-1.66)--(\i+.44,-1.66);
}
\node[anchor=east] at (.38,.6){column};
\node[anchor=east] at (.38,-.28){gap in row $i$};
\node[anchor=east] at (.38,-1.20){$x$ survives};
\node[anchor=east] at (.38,-2.12){eligible for $x$};
\foreach \i in {2,5,7,11}{
 \fill[wine!13] (\i-.4,.13) rectangle (\i+.4,-.69);
 \draw[wine,thick] (\i-.18,-.1) rectangle (\i+.18,-.46);
}
\foreach \i in {1,2,4,9,11}{
 \fill[sea!12] (\i-.4,-.79) rectangle (\i+.4,-1.61);
 \fill[sea] (\i,-1.20) circle (3pt);
}
\foreach \i in {2,11}{
 \draw[sea,very thick,rounded corners=2pt] (\i-.43,.17) rectangle (\i+.43,-2.56);
 \node[text=sea] at (\i,-2.12){$x$};
}
\draw[-{Stealth},sea,thick] (2,-2.65) -- (2,-3.32) -- (4.3,-3.32);
\draw[-{Stealth},sea,thick] (11,-2.65) -- (11,-3.32) -- (8.65,-3.32);
\node at (6.48,-3.32){choose one pair};
\node[anchor=west,text=wine] at (12.6,-.28){$s$};
\node[anchor=west,text=sea] at (12.6,-1.20){$O(s)$};
\node[anchor=west] at (12.6,-2.12){$O(s^2/N)$};
\node at (6.48,-4.08){$(\text{column},\,\text{completion})$};
\end{tikzpicture}
\caption{An occurrence $x$ of row $i$ can return only at an intersection of
the two marked sets. The illustration has two eligible columns. The bounds
at right concern the construction in Section~\ref{sec:cover}. The sets
depend on the same matchings, so their sizes alone would give only $O(s)$.}
\label{fig:gaps}
\end{figure}

\section{Balancing a whole row}\label{sec:flow}
\subsection{Bases in the contractions}
We recall the construction of live bases in~\cite[Section~2]{MM}.
At a column, contract the entries already played. Keep a basis of this
contraction from each row still to be used. We may also keep such a basis
from any test row, represented by a fresh parallel copy. We call the members
of these bases live at that column.

For any two bases $B,D$ there is a bijection $f:B\to D$ such that
$D-f(x)+x$ is a basis for each $x\in B$. Indeed the possible replacements
in $D$ span $x$, so Hall's condition follows from independence in $B$.
Fix such a bijection from the current live basis to each other one before
the draw. After playing $x$, delete $f(x)$ from the other basis. What remains
is a basis after contraction by $x$. All choices of bijections use fixed
rules local to the column and to the two bases involved.

At remaining rank $d$ make a bipartite graph $G$ between the $N$ columns
and the $N$ occurrences of the arriving row, joining a column to its live
occurrences. A perfect matching places the row. Every left degree is $d$.
We need a distribution close to uniform at each column even when the
right degrees vary. Below, a graph also denotes its incidence matrix,
$J$ has all entries $1/N$, and norms of matrices are Euclidean operator norms.

\subsection{A signed correction}
If a right degree is $d+E$, some relative adjustment of size at least
$E/(d+E)$ is necessary. We will pay $(1+o(1))E/d$ when the errors are small.
A fixed factor above one in this estimate would accumulate over many steps.

\begin{lemma}\label{index:lemma-5001}\label{lem:flow}
Suppose the right degrees lie in $d(1\pm\delta)$ and every two distinct
left vertices have at least $(1-\eta)d^2/N$ common neighbours.
Set $\lambda=\sqrt{\delta+\eta}$. For sufficiently small $\lambda$ there
is a doubly stochastic matrix $P$ supported on $G$ with
\[
 \left|dP_{jx}-1\right|\le \theta:=\frac{\delta}{1-10\lambda}
 \quad(jx\in G),\qquad
 \|P-J\|\le\lambda+\theta\sqrt{1+\delta}.
\]
\end{lemma}
\begin{proof}
Write $V=G/d$. The symmetric matrix $VV^{\mathsf T}-(1-\eta)J$ is
entrywise nonnegative, including on the diagonal, and its row sums
are at most $\delta+\eta$. Since $V$ has row sums one,
$(V-J)(V-J)^{\mathsf T}=VV^{\mathsf T}-J$. Consequently
$\|V-J\|\le\lambda$.

Let $S$ be any set of $aN$ right vertices with $a\le1/2$, and let
$p=V\ind_S$. Then
\begin{equation}\label{eq:cut}
 \sum_j(p_j-a)^2\le\lambda^2|S|,
 \qquad
 \sum_j\min(p_j,1-p_j)\ge (1-10\lambda)|S|.
\end{equation}
For $a\le1/4$ subtract $(2p_j-1)_+\le8(p_j-a)^2$ from $p_j$
and use $\sum p_j\ge(1-\delta)|S|$. For $a\ge1/4$ use the
Lipschitz bound $\min(p_j,1-p_j)\ge a-|p_j-a|$ and Cauchy--Schwarz.

Put capacity $\theta/d$ in both directions of every edge and prescribe
net inflow $1-\deg(x)/d$ at $x$ and zero at every left vertex.
The total demand is zero. For a cut take the side containing fewer
right vertices and call those vertices $S$. Its absolute demand is at
most $\delta |S|$. Even if each left vertex is put on the cheaper side,
the cut capacity is at least $\theta\sum_j\min(p_j,1-p_j)$.
Thus \eqref{eq:cut} verifies all transshipment inequalities.
Adding the signed net edge flows, oriented from left to right, to $V$
gives $P$. Since $|P-V|\le\theta V$ entrywise, the norm bound follows
from $\|V\|\le\sqrt{1+\delta}$.
\end{proof}

\subsection{Sampling a matching}
We give the switching argument of~\cite[Section~3]{MM} with a variable
spectral gap and a variable number of prescribed edges. This form will
also be useful after some entries have been fixed.

\begin{lemma}\label{index:lemma-5002}\label{lem:switch}
Let $P$ be doubly stochastic of order $v\le U$, $U\ge3$, with
$\|P-J_v\|\le1-\gamma$, where $J_v$ has entries $1/v$,
$0<\gamma\le1$, and $\max P_{ij}\le C_0/b$.
Draw a perfect matching $\pi$ with probability proportional to
$\prod_i P_{i,\pi(i)}$. Put $k=\lceil 24\log U/\gamma\rceil$.
Condition on any $a$ edges of positive joint probability.
For a further disjoint edge $xy$,
\[
 \Prob(\pi(x)=y\mid\text{prescribed edges})
 =P_{xy}\bigl(1+O(k(k+a)/b)\bigr)
\]
provided $k(k+a)/b$ is sufficiently small. The constants depend only on $C_0$.
\end{lemma}
\begin{proof}
Existence follows from double stochasticity. For a fixed matching put
$W_{ij}=P_{i,\pi(j)}$. Every positive power has entries at most $C_0/b$,
and for $\ell\ge k/3$ its entries differ from $1/v$ by at most $U^{-8}$.
The latter follows by taking powers on the orthogonal complement of
the constant vector.

Fix endpoints outside the prescribed left vertices. For $\ell=k$ or $k-1$,
walks of length $\ell$ with these endpoints, avoiding the prescribed
vertices and without repetitions other than coincident endpoints, have
total product weight
\begin{equation}\label{eq:walk}
 \frac{1+O(k(k+a)/b)}{v}.
\end{equation}
Indeed fixing a forbidden internal visit costs $O(1/(bv))$, since one
of the two segments has mixed. For a repeat at distance $0<t<\ell$
the weight is at most
$\max_w(W^t)_{ww}(W^{\ell-t})_{ij}$, of the same order. Sum over
the possible visits and pairs of times. Here $b\le C_0v$.

For a matching containing $xy$, switch along a simple directed $k$-cycle
starting at $x$, giving each vertex its successor's partner.
These cycles have weight \eqref{eq:walk} and remove $xy$.
In the reverse direction, from a matching missing $xy$, the first step
is forced from $x$ to $\pi^{-1}(y)$, of weight $P_{xy}$, followed by
a path of length $k-1$ back to $x$. The product of the matching weight
and the cycle weight is unchanged under reversal. Double counting gives
odds $P_{xy}(1+O(k(k+a)/b))$. Passing to probability costs a relative
$O(1/b)$, which is absorbed. The zero weight case is immediate.
\end{proof}

\subsection{Preserving the marginals exactly}
For the problem with fixed positions even a small systematic bias in
the matching law would enter the drift at every step. We can eliminate
it while keeping the joint bounds.

\begin{lemma}\label{index:lemma-5003}\label{lem:inverse}
In the notation of Lemma~\ref{lem:switch}, suppose
$b\ge C\gamma^{-2}\log^2 U$ for a sufficiently large $C=C(C_0)$.
There is a distribution on matchings with edge marginals exactly $P$
and with probability at most $(C'/b)^a$ for every set of
$a\le\lceil100\log U\rceil$ distinct edges.
\end{lemma}
\begin{proof}
For a doubly stochastic $Q$ write $\Phi(Q)$ for the matrix of edge
probabilities of its product-weighted matching. This is a continuous map
since its normalizing permanent is positive. On the compact convex set
\[
 \mathcal K=\{Q\text{ doubly stochastic}: P/2\le Q\le3P/2\}
\]
with entrywise inequalities, $2Q-P$ is doubly stochastic. Consequently
$\|Q-J_v\|\le1-\gamma/2$ by convexity. Lemma~\ref{lem:switch} gives
$|\Phi(Q)-Q|\le Q/4$ entrywise by taking $C$ sufficiently large.
Therefore the map
\[
                    Q\longmapsto P+Q-\Phi(Q)
\]
takes $\mathcal K$ into itself. Its row and column sums are one and the
perturbation from $P$ is at most $3P/8$. At a Brouwer fixed point
$\Phi(Q)=P$. Use the product-weighted matching of this $Q$.
Exposing the prescribed edges successively and using
Lemma~\ref{lem:switch} with gap $\gamma/2$ proves the joint estimate.
\end{proof}

\subsection{Two concentration estimates}
For clarity we record the probabilistic estimates used below.
For centred martingale differences with conditional log moment generating
functions bounded by $C t^2$ for $|t|\le c$, a deterministic weighted sum
with coefficients $w_i$ has absolute value at most
\begin{equation}\label{eq:bern}
 C'\left(\sqrt{z\sum w_i^2}+z\max|w_i|\right)
\end{equation}
except with probability $2\e^{-z}$. Multiply the conditional bounds
successively and choose $t$ of order
$\min(\sqrt{z/\sum w_i^2},1/\max|w_i|)$ with either sign.
For differences bounded in absolute value by $B$, with sum of conditional
variances at most $V_0$, the corresponding bound is
$C'(\sqrt{z V_0}+zB)$. This follows in the same way by expanding the
exponential for $|t|B\le1$. Both estimates apply to differences multiplied
by predictable indicators, including stopping before a failed test.

In the setting of Lemma~\ref{lem:switch} with $U=N$, $\gamma=1/2$ and
$b=d\ge\sqrt N$, let $Z$ count selected edges from any given list of
at most $2d$ distinct edges. Then, uniformly in the preceding history,
\begin{equation}\label{eq:exp}
 \E\exp(c_1Z)\le C_1 .
\end{equation}
Indeed for $a\le a_0=\lfloor c_2 d/\log N\rfloor$, conditioning on one
edge at a time gives $\E\binom Za\le C_2^a/a!$, with conflicting choices
contributing zero. For $j\le a_0$ this bounds $\Prob(Z\ge j)$ by
$C_2^j/j!$. Since $\log a_0\ge(\log N)/3$ for large $N$, the bound
at $a_0$ is $\exp(-\Omega(d))$. Now use $Z\le2d$ and take $c_1$ small.
Taylor expansion gives the centred hypothesis of \eqref{eq:bern}.

\section{All entries of the prescribed rows}\label{sec:rows}
We prove Theorem~\ref{th:rows} and a degree estimate for use in the
remaining sections. Use width $N$ and a catalogue of $M$ test bases.
Write
\[
 l=\log(NM),\qquad X=\sqrt{Nl},\qquad D=KX,\qquad d_0=\lceil C X\rceil .
\]
Only $d_0\le N$ needs consideration. The constants $K,H,C$ will be
chosen in this order. A test basis is maintained even after the same row
has arrived, using fresh parallel copies. Before playing a row, apply
Lemma~\ref{lem:flow} to its live graph and sample by
Lemma~\ref{lem:switch}. The correction can be chosen from the graph alone,
for example by minimizing the largest entrywise change from $G/d$.

For each test basis let $A_x(d)$ count the columns where occurrence $x$
is live, and let $B_{ij}(d)$ count the occurrences live in both $i$ and
$j$. Maxima below run over all test bases as well as the indicated indices.
We claim that with probability at least $1-(NM)^{-10}$, throughout
$N\ge d\ge d_0$,
\begin{equation}\label{eq:invariants}
 E_d:=\max_x|A_x(d)-d|\le D,\qquad
 B_{ij}(d)\ge (1-HX/d)d^2/N\quad (i\ne j).
\end{equation}
The estimates also hold if the sequence is chosen adaptively.

\subsection{One step}
Stop upon first violating \eqref{eq:invariants} and set all subsequent
martingale differences to zero. A step from $d$ to $d-1$ is taken on the
basis of the history through $d$, including the choice of the arriving row.
We suppress this conditioning in expectations. On an active step every
edge of the arriving graph has probability $(1\pm\alpha_d)/d$, where
\begin{equation}\label{eq:alpha}
 \alpha_d\le \frac{E_d}{d}
   + O_{K,H}\left(\frac{X}{d}\sqrt{\frac Xd}+
                     \frac{\log^2 N}{d}\right)
 \le \frac{2D}{d}.
\end{equation}
Indeed $\lambda\le\sqrt{(K+H)X/d}$ in Lemma~\ref{lem:flow}.
Take $C$ large enough that the corrected norm distance is at most $1/2$,
then apply Lemma~\ref{lem:switch}. Increasing $C$ and then $N$ gives
the last inequality.

\subsection{Individual occurrences}
Fix a test occurrence and put $x_d=A_x(d)-d$. The number $Z$ of its
deletions counts one specified edge at each live column, since the
exchange bijections were fixed before sampling. Hence
\begin{align}
 x_{d-1}&=(1-1/d)x_d+\xi_d+\beta_d,\qquad
 \xi_d=\E Z-Z,\nonumber\\
 |\beta_d|&\le (1+D/d)\alpha_d\le(E_d+b_d)/d,\qquad
 b_d=C_{K,H}\left(X\sqrt{X/d}+\log^2 N\right).
 \label{eq:individual}
\end{align}
There are at most $2d$ specified edges, so \eqref{eq:exp} applies.
Dividing by $d-1$ in the recurrence telescopes the linear part.
By \eqref{eq:bern} with $z=40l$, simultaneously for all endpoints and
occurrences, up to and including the first failure,
\begin{equation}\label{eq:rec}
 E_d\le M_d+dF_d,\quad M_d=C_3\sqrt{dl},\qquad
 F_d=\sum_{r=d+1}^N\frac{E_r+b_r}{r(r-1)} .
\end{equation}
Indeed the squared weights sum to $O(1/d)$ and $l\le d$.
The constant $C_3$ is independent of $K,H$.

The coefficient in \eqref{eq:individual} now enters directly. Substituting
\eqref{eq:rec} for $E_d$ gives
\[
 (d-1)F_{d-1}=(d-1)F_d+(E_d+b_d)/d
             \le dF_d+(M_d+b_d)/d.
\]
Consequently
\begin{equation}\label{eq:closed}
 E_d\le M_d+\sum_{r>d}\frac{M_r+b_r}{r}
 \le C_4X+O_{K,H}\bigl(X\sqrt{X/d}+\log^3 N\bigr).
\end{equation}
Here the sum of the noise terms uses $\sum_{r\le N}r^{-1/2}\le2\sqrt N$.
In particular $C_4$ is absolute.

\subsection{Common neighbours}
For a fixed pair put $y_d=1-N B_{ij}(d)/d^2$. When $y_d\ge0$ the loss
$Z=B_{ij}(d)-B_{ij}(d-1)$ is at most two and has expectation at most
$2(1+\alpha_d)B_{ij}(d)/d$. Thus
\[
 \E(y_{d-1}-y_d)
 \le \frac{N B_{ij}(d)}{(d-1)^2}
      \left(\frac{2\alpha_d}{d}+\frac1{d^2}\right)
 \le C_5 D/d^2 .
\]
The centred increment is bounded by $2N/(d-1)^2$ and has conditional
variance $O(N/d^3)$, since $\E Z^2\le2\E Z=O(d/N)$.
Multiply these centred differences by the predictable indicator of an
active step with $y_d\ge0$. Their sums to every endpoint $d$ have
absolute value at most
\[
 C_6\bigl(\sqrt{Nl}/d+Nl/d^2\bigr)\le 2C_6 X/d
\]
by the bounded version of \eqref{eq:bern}. If $y_d>0$, start at the
last crossing from negative values, or at $N$ if there was none.
The overshoot on the crossing step is at most $2N/d^2$, since the
change of denominator alone decreases $y$. The noise on the remaining
interval is bounded by the sum of two endpoint bounds. Summing the drift
gives $y_d\le C_7(D+X)/d$ with $C_7$ absolute.

\begin{research}\label{index:research-5001}
For matroids representable over a fixed finite field, what is the largest number of prescribed rows one can always place in independent columns without altering a given independent partial arrangement of bounded size?
\end{research}

\subsection{Closing the estimates and revealing the rows}
The exceptional probabilities above sum to less than $(NM)^{-10}$ by
a union bound over at most $2MN^3$ tests. Choose $K>2C_4+2$, then
$H>2C_7(K+1)$, then $C$ sufficiently large for \eqref{eq:alpha} and
\eqref{eq:closed}. Since $\log^3 N=o(X)$, neither inequality can be
the first to fail. This proves \eqref{eq:invariants}.

For a fixed sequence take its at most $N$ rows as the test catalogue in
the proof. The procedure needs only the arriving row. Its live bases can
be reconstructed by replaying the earlier contractions and local bijections
on that row. An earlier matching was computed without reference to future
test bases. If a meeting with an infeasible graph occurs outside the success
event the rule may report failure. This proves the first assertion with
an adjusted constant. For a finite catalogue, a finite perfect-information
game with no winning placement strategy would have an arrival strategy
forcing failure against every sequence of legal choices, by backward
induction. The positive success probability rules this out, completing
the proof of Theorem~\ref{th:rows}.

\begin{corollary}\label{index:corollary-5001}\label{cor:sub}
For a fixed sequence and a polynomial number of specified subsets $S$
of columns, one can also ensure, for every test occurrence and every
$d\ge d_0$, that
\[
 \left|\#\{j\in S:x\text{ is live at }j\}-d|S|/N\right|
       =O(\sqrt{N\log N}),
\]
when the number of test rows is polynomial. The constants may depend on
the polynomial degrees.
\end{corollary}
\begin{proof}
In \eqref{eq:individual} count only positions in $S$ and centre at
$d|S|/N$. The same bound on $\beta_d$ holds, with the original $E_d$.
Use \eqref{eq:rec} with a larger multiple of $l$ in the concentration
bound and the same $F_d$. Then apply \eqref{eq:closed}.
\end{proof}

The distinction between common and varying targets matters at zero
loss. For even $n$ label the occurrences by $(i,a)$ with $i,a$ modulo $n$.
In the first $n-1$ columns use the partition matroid requiring distinct
$a$, and in the last require distinct $i+a$. Each row is a basis in every
target. A square of permutations would leave each $a$ once for the last
column, whose sum of $i+a$ would then be $0$ modulo $n$. A permutation
of the residues has sum $n/2$ modulo $n$.

\section{Packing with a different basis in each cell}\label{sec:local}
We now allow each column to ask for its own subset of the rows. In
particular different columns may have different ranks. In row $i$ there
is a finite set of possible occurrences, disjoint from those in the other
rows. Column $j$ asks for $r_j$ rows and has a rank-$r_j$ matroid.
At each requested cell $(i,j)$ we are given a basis $B_{ij}$ of this
matroid consisting of occurrences of row $i$. The same occurrence can
belong to many of these bases. Its fractional usage under uniform choices is
\[
 w_x=\sum_{j:x\in B_{ij}}\frac1{r_j}\qquad(x\text{ in row }i).
\]
Discard unrequested rows and unused occurrences. Write $P_0$ for the total
number of memberships in the given bases, $U=(P_0+2)^4$ and $z=\log U$.

\begin{maintheorem}\label{index:maintheorem-5004}\label{th:local}
Suppose $r\le r_j\le2r$ for all $j$, $0<\delta\le1/2$, and
\[
 \max_x w_x\le1-\delta,\qquad \delta^3r\ge C z^3 .
\]
One can choose one occurrence per requested cell so that no occurrence
is used twice and the choices in each column form a basis.
\end{maintheorem}

\begin{corollary}\label{index:corollary-5002}\label{cor:frozen}
Suppose $h$ rows of an $n$ by $n$ square have already been permuted,
and their entries in each designated column are independent in its target.
Every remaining row is a basis of each of these targets. Put $r=n-h$.
Any set of at most $r-C'r^{2/3}\log r$ designated columns can be
completed simultaneously without moving a fixed entry or repeating an
occurrence, for sufficiently large $r$.
\end{corollary}
\begin{proof}
Contract each fixed independent set. Every remaining row spans the
contraction, so we may take a basis of size $r$ from it separately at each
cell. With $m$ designated columns, $P_0=mr^2$ and $w_x\le m/r$.
Apply Theorem~\ref{th:local} with $\delta=C'(\log r)/r^{1/3}$.
The unused occurrences can be put in the other cells in any order.
\end{proof}

\subsection{Counting the tests for an independent transversal}
We shall need to retain many possible choices at once, including after
some of the rows have been used in other columns.

\begin{lemma}\label{index:lemma-5004}\label{lem:rado}
Let $H_1,\ldots,H_a$ be disjoint labelled bases of a rank-$a$ matroid
on their union. Mark occurrences independently with probability $p$.
For each nonempty $S\subseteq[a]$ and flat $F$ of rank $|S|-1$, put
$W(S,F)=\bigcup_{i\in S}(H_i\setminus F)$.
If $p a\ge C\log U$ and $U\ge a+2$, then except with probability
$\exp(-c p a)$ every $W(S,F)$ has at least $p|W(S,F)|/2$ marked members.
Moreover, given any marks with that property, if each marked occurrence is
retained independently with probability at least $v$, and $pva\ge C\log U$,
the retained sets have an independent transversal except with probability
at most $U^{-10}$.
\end{lemma}
\begin{proof}
Write $t=|S|$. For $t\le a/2$, at most $U^{3t}$ pairs are possible
by describing the flat by a basis, and $|W|\ge at/2$. For $t>a/2$
put $b=\min_{i\in S}|H_i\setminus F|$ and $f=a-t+1\le b$.
There are at most $U^{6b}$ pairs for fixed $b$. Indeed specify the
omitted rows, a minimizing row and its $b$ omitted occurrences, and
$b-f$ further occurrences extending its intersection with $F$ to a
basis of $F$. Here $|W|\ge ab/2$. The Chernoff bound for marking
and the bound $\exp(-vp|W|/2)$ for missing all marked witnesses
are summable with the stated errors. Hitting all the tests is precisely
Rado's condition~\cite{Rado}, since a set of rank below $t$ lies in a
flat of rank $t-1$.
\end{proof}

\subsection{Leaving positions for the end}
The proof of Theorem~\ref{th:local} adapts the early holes and marking
argument of~\cite{MM}. Two changes are important here. A row may require
many more columns than the rank of a single target, and the columns
updating a given occurrence can be a small fraction of the whole.
We estimate the variance by counting just these updates.

Set
\[
 p=\delta/10,\qquad q=c_0\delta/z
\]
with a sufficiently small absolute $c_0>0$. Leave each requested cell
as a hole independently with probability $q$. Process the rows in a
common random order. We can fix the order and holes with the following
properties. Each column has between $qr_j/2$ and $2qr_j$ holes.
For each $x$ at most $4qr$ of its memberships are holes, since it has
at most $2r$ memberships. At a step with fraction $u$ of the rows still
to come, including the current one, put $b=\max(qr,ur)$. Then the rank
$d_j$ left in each column just before the step satisfies
\begin{equation}\label{eq:scale}
 b/2\le d_j\le 8 b .
\end{equation}
Indeed $d_j$ counts the remaining requests plus earlier holes.
The remaining requests are hypergeometric with mean $ur_j$.
For $u\ge q$ their number is between half and twice the mean, and
for $u<q$ it is at most $2qr_j$, simultaneously with positive probability.
The assertions follow from the binomial and hypergeometric tail bounds
and a union bound, since $qr\gg z$. Call a requested cell which is not
a hole active.

Maintain live bases including at holes, as in Section~\ref{sec:flow}.
At the step for row $i$, mark its occurrences independently with
probability $p$. They will be available only for holes. Even a row with
no active cell receives marks. At active cells choose distinct unmarked
occurrences by the rule below and update the live bases. A column with
no active cell at this step undergoes no change.

\subsection{The matching rule}
For a given row and occurrence $x$ let $L_{ij}$ denote the current live
basis, and track
\begin{equation}\label{eq:loads}
 X_S=\sum_{j\in S}\frac{\ind_{\{x\in L_{ij}\}}}{d_j}.
\end{equation}
Take $S$ to be all requests of this row up to just before it is played,
and separately its holes through the end. The initial bounds are
$1-\delta$ and $4q$. Stop if the respective upper bounds
$1-\delta/2$ and $8q$ fail. Also stop if an active cell has fewer than
$(1-2p)d_j$ unmarked choices. Given the past, the latter failure has
probability at most $U\exp(-c pqr)\le U^{-100}$. Indeed
$pqr$ is a constant multiple of $\delta^2r/z$.

Make a matrix with one row for each active column, assigning weight
$1/c_j$ to each of its $c_j$ unmarked live occurrences. Its column
sums are at most $(1-\delta/2)/(1-2p)\le1-\delta/4$.
For $a$ active columns pad the occurrence set with unused symbols to
order $v$ at least its size plus $\lceil100(a+r)/\delta\rceil$, taking
the smallest such integer. This is at most $U$. Append $v-a$ identical
rows sharing the deficits of the column sums equally. The resulting
doubly stochastic matrix has maximum entry $O(1/b)$. For a vector
orthogonal to the constants, write $y$ for its image on the active rows.
The full squared image norm is
\[
 \|y\|^2+\frac{(\sum y_j)^2}{v-a}
 \le (1+a/(v-a))\|y\|^2 .
\]
The active squared operator norm is at most $1-\delta/4$ by the row and
column sums. Thus the spectral gap is at least $c\delta$. Moreover
$b\ge qr\ge C c_0 z^2/\delta^2$, so we can use
Lemma~\ref{lem:inverse}. Play the active part of its matching.
Conditional on successful marks we obtain the chosen weights exactly.
Averaging over the marks, the probability of playing any given
live occurrence in an active cell, counting a failed mark test as no play,
is
\begin{equation}\label{eq:uniform}
             1/d_j+O(U^{-95}),\qquad\text{and at most }1/d_j.
\end{equation}
Indeed before any tests the mean of the uniform weight on the unmarked
subset, zero if empty, is $(1-p^{d_j})/d_j$ by symmetry. Discarding bad
mark outcomes costs at most $U^{-100}$. Any $a'\le\lceil100z\rceil$
specified active edges have joint probability at most $(C_9/b)^{a'}$
by the same lemma.

\subsection{Controlling the usages}
For either variable $X=X_S$ let $Y$ be the part of its current weight
in columns active at this step. For such a live incidence the increment
is
\[
 \frac{1/d_j-\ind_{\{x\text{ deleted at }j\}}}{d_j-1}.
\]
On a mark failure freeze the process. By \eqref{eq:uniform} the absolute
conditional drift is $O(U^{-90})$.
There are at most $8bY$ possible deletions and each
has one preimage. For their number $Z$, the joint estimate gives
$\E\binom Zk\le(C_{10}Y)^k/k!$ up to $k=\lceil100z\rceil$.
Thus the conditional second moment of the increment is $O(Y/b^2)$,
using $Y\le X\le1$ and the first two factorial moments.
Replacing the increment by zero for $Z>\lceil100z\rceil$ changes its
mean by $O(U^{-90})$ and with probability $1-o(1)$ never occurs
in the entire construction. In fact if $D$ is the truncated increment, then
$\E[D^2\exp(c b|D|)]\le C_{11}Y/b^2$. To see this, use
$b|D|\le C_{12}(Y+Z)$ below the cutoff and sum the bounds
$\Prob(Z=j)\le(C_{10}Y)^j/j!$ there for $j\ge1$.
After centring, the conditional log moment generating function is
therefore at most $C_{13}t^2Y/b^2$ for $|t|\le cb$, by Taylor's formula.

The rank may be unchanged at many successive steps. To sum the bounds,
write $x_*=1$ or $8q$ for the appropriate upper bound. In any block with
$B\le b<2B$, there are at most $16 Bx_*$ live incidences of this variable
at the start. Each of them undergoes at most $16B$ updates, each of
weight at most $2/B$. The set of live incidences only decreases. Hence,
summing over dyadic blocks down to $qr$,
\begin{equation}\label{eq:dyadic}
 \sum_{\rm steps} Y/b^2=O(x_* /(qr)).
\end{equation}
This bound holds along every stopped history. Use the exponential
estimate just proved for $|t|\le cqr$, subtracting
$C_{13}t^2Y/b^2$ in the exponent at each step. By \eqref{eq:dyadic}
the total subtracted is $O(t^2 x_* /(qr))$. Optimizing as in
\eqref{eq:bern}, with $40z$ in place of $z$, bounds the centred sums. Including the drift, all changes from the initial values
are bounded simultaneously with probability $1-o(1)$ by
\begin{equation}\label{eq:err}
 O\left(\sqrt{\frac{x_*z}{qr}}+\frac{z}{qr}\right)+O(U^{-80}).
\end{equation}
For $x_*=1$ this is below $\delta/2$ since $\delta^2qr\ge C c_0 z^2$.
For $x_*=8q$ it is below $4q$ since $q^2r\ge C c_0^2 z/\delta$.
In both cases take $C$ sufficiently large. Thus with probability $1-o(1)$
no control fails.
At the end each occurrence belongs to at most $32q^2r$ live hole
bases, by \eqref{eq:loads} and $d_j\le4qr$.

\subsection{Why the marks still work}
The marks of a row can affect the choices in other columns and thereby
influence the final live bases in a hole. We compare the history of a
single column with a law in which this dependence disappears.

Fix $j$. Observe just its choices at active steps and the marks of
its requested hole rows at their own steps. Under a reference law choose
uniformly from the whole live basis at each active step of $j$, and
independently sample Bernoulli $p$ marks for its hole rows. Locality of
the bijections makes this a well-defined history whose final hole bases
are independent of these marks. For every event $\mathcal A$ determined by the local history,
\begin{equation}\label{eq:density}
 \Prob(\mathcal A\text{ and main stage succeeds})
          \le \Prob_{\rm ref}(\mathcal A).
\end{equation}
Indeed, given a surviving global past, the mass of any next choice in
an active cell of $j$ is at most $1/d_j$ by \eqref{eq:uniform}.
At a hole step the fresh marks have the reference distribution before
any histories are discarded. The same bounds hold on averaging over
compatible global pasts. Multiplication proves the inequality for each
local history and summation gives \eqref{eq:density}.

The final $a$ holes of this column have live bases of rank $a\ge qr/2$.
Under the reference law the first assertion of Lemma~\ref{lem:rado}
fails with probability at most $\exp(-c pqr)$. By \eqref{eq:density}
and a union bound there exists a successful history with enough marked
witnesses for every column.

Fix this history. Independently for each marked occurrence with a live
hole, assign it uniformly to one of its live holes. In a single column
the retention events for distinct occurrences are independent, with
probability at least $v=1/(32q^2r)$. Since $pva\ge p/(64q)$, our
initial choice of $c_0$ makes the second assertion of
Lemma~\ref{lem:rado} applicable simultaneously by a union bound.
Choose a transversal in each contraction. The marks were excluded from
the main choices and each was assigned to only one hole. This proves
Theorem~\ref{th:local}.

\section{Completing a square with repetitions in prescribed rows}\label{sec:square}
\begin{corollary}\label{index:corollary-5003}\label{cor:square}
Fix any $h\ge C L$ rows as a reserve, $h\le n$. Split the $n$ columns in
advance into two groups of sizes $\lfloor n/2\rfloor$ and $\lceil n/2\rceil$.
There is a square of transversal bases in which every row outside the
reserve is a permutation, and within either group no occurrence is used
twice. In particular all omissions and repetitions lie in the reserve
and each occurrence is used at most twice.
\end{corollary}
\begin{proof}
Play the other $n-h$ rows using Theorem~\ref{th:rows}, with the reserve
rows included as test bases. By Corollary~\ref{cor:sub} each reserve
occurrence belongs to at most $h/2+O(L)\le 3h/4$ live bases in each
group. Now apply Theorem~\ref{th:local} to each group separately with
$r=h$ and $\delta=1/4$.
\end{proof}

More generally choose group sizes $n-\ell$ and $\ell$ with $\ell\le n/2$.
The same proof works as soon as
\[
 \frac{\ell}{n}\ge C_*\left(\frac{L}{h}+
                     \frac{\log n}{h^{1/3}}\right).
\]
Indeed the larger normalized usage is at most $1-\ell/n+O(L/h)$, so
$\delta=\ell/(2n)$ suffices. There are then at most $\ell$ omissions per
reserve row and at most $h\ell$ omissions altogether.

\subsection{Keeping all but a prescribed rectangle fixed}
The two groups in Corollary~\ref{cor:square} permit a second completion
on precisely the same entries outside a small rectangle.

\begin{theorem}\label{index:theorem-5001}\label{th:joint}
Choose $h$ rows and $\ell\le n/2$ columns subject to
\begin{equation}\label{eq:trade}
 \ell/n\ge C_*\left(L/h+(\log n)/h^{1/3}\right).
\end{equation}
There is a filling outside their product with both of the following
extensions.
\begin{enumerate}
\item Every row is a permutation, the other $n-\ell$ columns are bases,
and the $\ell$ chosen columns have rank at least $n-h$.
\item All columns are bases, every occurrence is used at most twice,
and deleting the cells of the rectangle removes every repetition.
\end{enumerate}
In particular one may take $h=\ell=\lceil C'(n\log n)^{3/4}\rceil$.
\end{theorem}
\begin{proof}
The two-group construction gives the second filling. Outside the
rectangle each row has distinct occurrences, since in a reserved row all entries outside the rectangle lie in the larger group. Permute the unused
occurrences of each such row into the rectangle. The $n-h$ unchanged
entries in each of its columns were independent. This gives the first
filling. Substitution verifies the last assertion.
\end{proof}

\begin{corollary}\label{index:corollary-5004}\label{cor:retained}
Let $h=\ell=\lceil C'(n\log n)^{3/4}\rceil$ as in
Theorem~\ref{th:joint}. The very same $n-h$ full columns are contained
both in a square of row permutations of minimum column rank $n-h$ or
more and in a cover by
\[
                 n+h+O(\sqrt{h\log h})
\]
transversal bases with all multiplicities one or two. The cover retains
the entire second filling of Theorem~\ref{th:joint}. The additional
targets may be chosen after the two fillings, subject to the common
basis hypothesis.
\end{corollary}
\begin{proof}
Put $u=h+\lceil C''\sqrt{h\log h}\rceil$, with $C''$ large.
In the second filling, each of the $h$ reserved rows has at most $h$
omissions and equally many doubled occurrences. In each such row
take a set of $u$ occurrences including all omissions and avoiding
all doubled occurrences. This is possible as $n-h\ge u$. These sets
are independent in every additional target, so Theorem~\ref{th:rows}
at width $u$ puts them into $u$ independent columns. Keeping those
entries fixed, Corollary~\ref{cor:frozen} fills the $u$ columns from
the other $n-h$ rows without repetition in this addition, since
$u=o(n-h)$. One can extend the fixed injections to permutations in
auxiliary positions when applying that corollary. All omissions have
now been covered, and no occurrence has a third use.
\end{proof}

\subsection{An obstruction with fixed rows}
The dependence on the remaining rank in Corollary~\ref{cor:frozen}
has a simple obstruction. Take a path on $n$ vertices and join a new
vertex to all of them by spokes $e_1,\ldots,e_n$. In the graphic matroid
take row $i$ to be the path and $e_i$. One can form a full square by
using a Latin square on the path edges and a single spoke symbol.
Instead freeze $1\le h<n$ rows with all their spokes in the first
column and a Latin rectangle on the path edges in the other columns.
All fixed parts are independent. Every spanning tree requires a spoke,
so at most $n-h+1$ columns can be bases. In particular one can designate
at most $n-h$ columns away from the first if they are all to be bases.

\subsection{Edge colourings with permutations}
Give each edge $ij$ of $K_{n,m}$ a permutation $\pi_{ij}$ of $[n]$.
Its two ends read a colour $a$ as $a$ and $\pi_{ij}(a)$, respectively.
Properness requires distinct readings at each vertex.

\begin{corollary}\label{index:corollary-5005}\label{cor:distort}
Suppose all edges at $h$ vertices on the side of size $n$ have been
coloured properly, and $r=n-h$ is sufficiently large.
For $m\le r-Cr^{2/3}\log r$ this precolouring extends for every
choice of the edge permutations. In the opposite orientation, on
$K_{t,n}$ with $t\le n-C L$, one can colour the stars on the side of
size $t$ irrevocably on arrival with probability at least $1-n^{-10}$
for each fixed input.
\end{corollary}
\begin{proof}
Row $i$ has the $n$ occurrences $(i,a)$.
Column $j$ has the partition matroid with parts determined by
$\pi_{ij}(a)$. In the first assertion extend the initial injections to
permutations on paper, designating only the $m$ requested columns in
Corollary~\ref{cor:frozen}. In the second assertion apply
Theorem~\ref{th:rows}.
\end{proof}

\begin{research}\label{index:research-5002}
Does every geometric component of the failure locus force at least one dependent row, in every characteristic?
\end{research}

\section{A cover with almost the maximum number of choices}\label{sec:cover}
Fix $0<\varepsilon<1$. In Theorem~\ref{th:cover} we shall obtain
\[
 T=\lfloor(1-\varepsilon)n/s\rfloor .
\]
The bound $Ts\le n$ is necessary by counting within one row. The constant
in $s=\lceil C L\rceil$ may depend on $\varepsilon$. Write
$\rho=\varepsilon/100$.

\subsection{The extra coordinates}
Let $N=n+s$. Extend each target by the direct sum with a free matroid
of rank $s$. Append its basis to each row, using parallel copies of
the same $s$ new elements, called dummy elements. Apply the construction
of Section~\ref{sec:rows} for $n$ steps and keep a test copy of each
extended row throughout. At every column the set of live dummy elements
is the same in every test row. Indeed a surviving dummy can only be
exchanged with its own parallel copy, so a real entry deletes a real
entry and a dummy deletes the same dummy in all test rows.

Let $m_j(d)$ count the live dummies at column $j$ at rank $d$.
Erasing the dummy plays leaves independent partial transversals $I_j$
partitioning all the original occurrences. The number of gaps in $j$ is
\[
 h_j=s-m_j(s),\qquad |I_j|=n-h_j .
\]
Every row with a gap in $j$ offers a basis of $h_j$ real occurrences
in $M_j/I_j$, namely the real part of its final test basis there.
Let $G_x$ denote the number of columns with a gap in the row of $x$
where $x$ belongs to this final basis. We prove that simultaneously
\begin{equation}\label{eq:two}
 m_j(d)\le(1+\rho)sd/N\quad (N\ge d\ge s),\qquad
 G_x\le(1+\rho)s^2/N.
\end{equation}

\subsection{A survival estimate}
Use the controls \eqref{eq:invariants} with $M=n$ and $D=K\sqrt{N\log(Nn)}$.
Fix $a=\lceil A_\rho\log N\rceil$. For any $a$ distinct live incidences
of one test basis at rank $u$, the conditional probability that all
survive to rank $d\le u$, $d\ge s$, and the controls hold throughout
that interval, is at most
\begin{equation}\label{eq:survive}
 (d/u)^a\exp\bigl(O((aD+a^2)/d)\bigr).
\end{equation}
A live incidence specifies an occurrence and a column. At rank $r$
the $a$ required deletion edges are distinct by bijectivity within
each column. Each has probability at least $(1-2D/r)/r$ and any pair
has joint probability $O(1/r^2)$ by Lemma~\ref{lem:switch}, including
conflicting pairs with probability zero. Hence avoiding them all has
probability at most
$1-a/r+O((aD+a^2)/r^2)$. Multiplication along surviving histories gives
\eqref{eq:survive}. The event of retaining the controls is included
in the probability throughout. This avoids conditioning the transition
law on future success.

For the first bound in \eqref{eq:two}, choose $a$ out of the $s$ initial
dummy incidences at a fixed column. On histories satisfying the controls
through $d$ the resulting factorial moment, with the other histories
given weight zero, satisfies
\[
 \E\left[\ind_{\rm controls}\binom{m_j(d)}a\right]
 \le \frac{(sd/N)^a}{a!}\exp\bigl(O((aD+a^2)/d)\bigr).
\]
We use the following elementary observation twice. If $\mu\ge s^2/N$,
then for $Y>(1+\rho)\mu$,
$\binom Ya\ge ((1+\rho)\mu-a)^a/a!$.
Take $A_\rho$ large and then $C$ so large that $a/\mu$ and $D/s$
are sufficiently small multiples of $\rho$. The displayed moment
therefore excludes a violation with probability at most $N^{-12}$ for
each $j,d$ on controlled histories. In fact the same calculation proves
the first bound with $\rho/10$ in place of $\rho$.

\subsection{A gap and a surviving occurrence}
Fix $x$ and expose the history just before its own row is played, at rank
$r$. At most $r+D$ columns currently contain $x$ in the test basis.
Its test copy will be updated on this step and on all subsequent steps.
In any specified $a$ of these columns a dummy must be played now to
make them all eligible. Given the first estimate with $\rho/10$ through
this step, that has probability at most
\begin{equation}\label{eq:dummy}
 \left((1+\rho/10)\frac{s}{N}
        \left(1+O\left(\frac{D+\log^2 N}{r}\right)\right)\right)^a .
\end{equation}
Indeed sum over the possible dummy edges, bounding successive conditional
probabilities by Lemmas~\ref{lem:flow} and~\ref{lem:switch} with at most
$a$ previously prescribed edges. Here the constant in $O(\cdot)$ may
depend on $\rho$. At a dummy play $x$ survives. From rank $r-1$ apply
\eqref{eq:survive} to its incidences in these $a$ columns. Combining
the two bounds gives, on the good histories just specified and retaining
the controls to the end,
\[
 \E\left[\ind_{\rm good}\binom{G_x}a\right]
 \le \frac1{a!}
 \left((1+\rho/10)\frac{s^2}{N}\frac{r+D}{r-1}\right)^a
 \exp\left(O_\rho\left(\frac{a(D+a+\log^2 N)}{s}\right)\right).
\]
Since $D/s$ can be made arbitrarily small and $\log^2 N=o(s)$,
the same factorial moment argument bounds the failure probability
by $N^{-12}$. Taking a union bound with \eqref{eq:invariants} proves
the existence of a history satisfying \eqref{eq:two}.

\subsection{A direct proof of the covering bound}
For just one completion, assign each real occurrence $x$ independently
and uniformly to one of its $G_x$ eligible columns, leaving it unassigned
if $G_x=0$. For a particular column, the occurrences in its live hole
bases are retained independently with probability at least
\[
                  v=\frac{N}{(1+\rho)s^2}.
\]
Since $h_jv\ge N/(3s)\gg\log N$, Lemma~\ref{lem:rado} with $p=1$
gives independent transversals in all the contractions simultaneously
with positive probability. No real occurrence was assigned twice, so
its total multiplicity is one or two. This proves the square-root bound
using only the row process and the elementary counting of flats.

\subsection{Packing the choices together}
Make $T$ copies of each contracted column with just its missing rows as
requests. Use the final live real bases for the cells. In this instance
of Theorem~\ref{th:local},
\[
 s-(1+\rho)s^2/N\le h_j\le s,\qquad
 w_x\le \frac{T(1+\rho)s^2/N}{s-(1+\rho)s^2/N}\le1-\varepsilon/2 .
\]
All ranks are between $\lceil s/2\rceil$ and $s$ for large $n$, and the
total number of memberships is polynomial in $n$. Applying that theorem
with $\delta=\varepsilon/2$ makes all choices disjoint at once. Adding
them to their respective $I_j$ proves Theorem~\ref{th:cover}.

\begin{corollary}\label{index:corollary-5006}\label{cor:edit}
For any $n$ target matroids one can leave at most $s$ cells vacant in
each row and in each column of a square so that the filled cells use
distinct occurrences and admit both of the following extensions.
One extension permutes every row. The other has a basis in every column,
uses no occurrence more than twice, and has $T$ choices per column that
can be made independently.
\end{corollary}
\begin{proof}
Append $s$ targets and then retain the original $n$ cores from
Theorem~\ref{th:cover}. There were $s$ gaps per row before restricting
and at most $s$ gaps in each column. Either fill by the unused occurrences
in each row or take one of the designated completions in each column.
\end{proof}

\section{Occurrence counts in consecutive blocks}\label{sec:interval}
For a common target, Mani and Mittal~\cite[Theorems~1 and~2]{MR}
give an additive $O(\log(2n))$ bound for any requested length and
uniform multiplicity $k$ for every $k\ge Cn^{3/2}(\log(2n))^{5/2}$.
Here we obtain a constant error in a single cyclic list, simultaneously
for all its intervals, in a range that includes small multiplicities.

\begin{theorem}\label{index:theorem-5002}\label{th:interval}
For $n$ bases in one rank-$n$ matroid there is a cyclic list of
$\Omega(n^{3/2}/\sqrt{\log n})$ transversal bases with the following
property. For every interval of $b$ consecutive positions, up to one
circuit, the number $m_x$ of uses of each occurrence $x$ satisfies
\[
 |m_x-b/n|<2.
\]
In particular every interval of $kn$ positions has
$m_x\in\{k-1,k,k+1\}$ for every occurrence.
\end{theorem}
\begin{proof}
Use Theorem~\ref{th:cover} with $\varepsilon=1/2$ and $s=\lceil C L\rceil$.
In each of $T$ rounds list the $N=n+s$ cores in the same order,
using completion $a$ in round $a$. Each occurrence belongs to one
core and to at most one completion in the entire list. Consequently
\[
 \lfloor b/N\rfloor\le m_x\le\lceil b/N\rceil+1,\qquad
 0\le b/n-b/N\le Ts/n\le1/2 .
\]
These inequalities prove the claim even for intervals crossing the join.
\end{proof}

For many nonintegral averages one can attain both adjacent integers as
the only permitted counts, even with prescribed target matroids. We give
the quantitative range since no assertion about divisibility is needed.

\begin{theorem}\label{index:theorem-5003}\label{th:round}
Fix $0<\varepsilon<1$. For integers $k\ge1$ and $a$ with
\[
 C_\varepsilon k\sqrt{n\log n}\le a\le (1-\varepsilon)n,
\]
any $kn+a$ targets admit transversal bases using each occurrence
$k$ or $k+1$ times.
\end{theorem}
\begin{proof}
Divide the targets into $k$ groups of sizes $n+s_i$, where the $s_i$
differ by at most one and sum to $a$. In each group construct just the
cores and live hole bases of Section~\ref{sec:cover}. Its estimates
\eqref{eq:two} hold uniformly for
$\lceil C L\rceil\le s_i\le (1-\varepsilon)n+1$.
Indeed $N=n+s_i\le2n$, $D/s_i$ is bounded by the same small constant
and $s_i^2/N$ still dominates the required multiple of $\log N$.
Use $\rho=\varepsilon/100$. Combine all the hole requests, identifying
the same occurrence across the groups. Their ranks lie between
\[
 s_i\left(1-(1+\rho)s_i/(n+s_i)\right)
 \quad\text{and}\quad s_i.
\]
The lower bound exceeds $(1/2+c_\varepsilon)s_i$ for large $n$, so
the ranks are within a factor two even across groups.
The combined fractional usage of any occurrence is at most
\[
 \sum_i\frac{(1+\rho)s_i}{n-\rho s_i}
 \le\frac{1+\rho}{1-\rho}\frac an
 \le 1-\varepsilon/2.
\]
Theorem~\ref{th:local} now packs all extra choices disjointly. Each
occurrence appears in precisely one core in each group.
\end{proof}

\section{A large packing inside a cover}\label{sec:both}
We prove Theorem~\ref{th:both}. A packing of size close to $n$ leaves
few occurrences per row. Its unused occurrences might nevertheless
concentrate on a low-rank flat. We first exclude this and a second kind
of concentration in the random construction of Mani and Mittal.

\subsection{The information used from the packing proof}
Let $E$ be the set of $n^2$ occurrences. Fix in advance at most $n$
additional target matroids on $E$, each having all rows as bases.
Write $m=n-\lceil4pn\rceil$ with $p=\Theta(L/n)$ as in
\cite[Sections~5 and~10]{MM}. We use the following features of their
construction, specifying the source since the numerical packing theorem
alone would not imply them.

In the main stage of \cite[Section~5]{MM} the active columns at row $i$
are fixed in advance. Write $\tau_i n$ for $n$ minus their number.
By their choice of the hole probabilities and the fixed pattern,
\begin{equation}\label{eq:tau}
 p\le\tau_i,\qquad \max_i\tau_i=o(1),\qquad \sum_i\tau_i=O(L).
\end{equation}
Indeed $\tau_i=1-m/n+|J_i|/n$ in their notation, where
$|J_i|/n=(1+o(1))q_i$, $\sum_i q_i=O(L)$ and $\max_i q_i=o(1)$.
At row $i$ they independently mark occurrences with probability $p$
in early rows and zero in late rows. They match the allowed occurrences
to the active columns and extra dummy vertices. On admissible histories
and successful mark tests their doubly stochastic matrix has norm distance
at most $1/2$ from the constant matrix, largest entry $O(1/\sqrt n)$
and each dummy entry at most $3/n$, by the verification in
\cite[Section~6.4]{MM}. There are at most $\tau_i n$ dummy vertices.

Let $U_i$ be the marks together with the partners of the dummy vertices.
These are precisely the occurrences of row $i$ left after its active
choices. On success the final packing retains all active choices, hence
its unused set $R$ satisfies $R\cap B_i\subseteq U_i$. The main stage and
subsequent completion succeed with probability $1-o(1)$ by
\cite[Sections~6--10]{MM}. We always use joint probabilities with success.
For estimating upper tails we may set $U_i=\varnothing$ on a failure
before the matching at this step or after any earlier stop.

\begin{lemma}\label{index:lemma-5005}\label{lem:unused}
For fixed $A\subseteq B_i$, conditional on the past of the main stage,
\[
 \E|A\cap U_i|\le C_1\tau_i |A|,\qquad
 \E\exp(t|A\cap U_i|)\le\exp(C_1t\tau_i|A|)
 \quad(0\le t\le c/\log n).
\]
\end{lemma}
\begin{proof}
Fix the marks passing the tests. Tilt the matching law by
$\exp(tY)$ where $Y$ counts dummy partners in $A$.
A cycle in Lemma~\ref{lem:switch} changes $Y$ by $O(\log n)$.
Thus the double count bounds tilted edge odds by at most a constant
times the edge weight, as in \cite[Section~3]{MM}. Summing over dummy
edges into $A$ bounds the tilted mean by $C\tau_i|A|$.
Integrate the derivative of the log moment generating function from zero.
The independent marks have moment generating function at most
$\exp(p|A|(\e^t-1))$ before any discards. This proves the exponential
bound and its derivative at zero gives the first assertion.
\end{proof}

\subsection{Two simultaneous estimates on flats}
For the upper tail we need a bound on how many unused occurrences can
lie in a flat. For completion we need a lower bound on how many
\emph{used} occurrences lie outside a flat in a given collection of
rows. These estimates serve different purposes even for a single target.

There is a successful packing such that for every additional target and
every flat $F$ of rank $a$ in that target,
\begin{equation}\label{eq:upperflat}
 |R\cap F|\le C_2 L a .
\end{equation}
Indeed take $A=B_i\cap F$ in Lemma~\ref{lem:unused}, so $|A|\le a$.
Iterating at $t=c/\log n$ gives failure probability
$\exp(-\Omega(La/\log n))$ for $a\ge1$ by \eqref{eq:tau}.
There are at most $n^{2a}$ rank-$a$ flats per target, and the rank-zero
flat is empty.

We may simultaneously require that for each proper flat $F$ and each
set $S$ of at least $n/4$ rows, writing $b=\min_{i\in S}|B_i\setminus F|$,
\begin{equation}\label{eq:largeflat}
 \sum_{i\in S}|B_i\setminus(F\cup R)|\ge nb/16 .
\end{equation}
To see this, fix $F,b$. Call a row bad if $a_i=|B_i\setminus F|\ge b$
and $U_i$ contains more than half of these $a_i$ occurrences.
By Lemma~\ref{lem:unused} and \eqref{eq:tau}, conditionally at each step,
its probability is at most
$\min(o(1),\exp(-c' b/\log n))$. For a given set of $\lceil n/8\rceil$
rows multiply these bounds in chronological order. Summing over the
choices of rows still gives
$\exp(-\omega(n)-\Omega(nb/\log n))$, using the geometric mean of the
two bounds. Only $n^{O(b)}$ flats can occur for this $b$, since one row
has exactly $b$ elements outside $F$ and at most $b$ further elements
are needed to span $F$ together with its intersection with that row.
Union bounding over targets and $b$ shows that fewer than $n/8$ rows
are bad for every relevant pair. This implies \eqref{eq:largeflat}.

\subsection{Partition of the unused occurrences}
We recall a consequence of the cooperative colouring argument of
Aharoni, Berger, Chudnovsky, Havet and Jiang~\cite[arXiv v2, proof of Theorem~5 and Theorems~6--7]{ABC}.
Given $2k$ pairs of matroids on a common ground set, each individual
matroid partitionable into $k$ independent sets, one can partition
the ground set among the pairs with each part independent in both
members of its pair. Indeed on any nonempty subset $S$ the vector
$\ind_S/k$ is feasible in both independence polytopes on $S$.
By matroid intersection integrality~\cite[Chapter~41]{Sch} the complex of common independent
sets has a face of size at least $|S|/k$. This complex is the matching
complex of the sum of the two rank functions, a $2$-polymatroid.
Its connectivity parameter (connectivity plus two) is at least
$|S|/(2k)$ by the matching complex bound in~\cite{ABC}. Taking the join
over the $2k$ colours gives parameter at least $|S|$. The topological
Hall theorem applied to the parts consisting of the colour copies of
each element gives the partition.

Use $k=\lceil C_3L\rceil$ and $u=2k\le n$, where $C_3$ is sufficiently
large. Use the first $u$ additional targets, repeating a target in the
preliminary list if necessary. In each pair take the partition matroid
allowing one entry per row, and the additional target restricted to $R$
and truncated to rank at most $\lfloor n/2\rfloor$. The first matroid
is $k$-colourable since every row has $n-m$ unused occurrences.
The second is $k$-colourable by the matroid partition theorem~\cite{Ed},
using \eqref{eq:upperflat} on closures and
$|R|=n(n-m)\le k\lfloor n/2\rfloor$. We obtain independent partial
transversals $I_j$ partitioning $R$, each of size at most $n/2$.

\subsection{Using each packed occurrence at most once more}
Assign each member of $E\setminus R$ independently and uniformly to
one of the $u$ additional columns. Fix such a column with core $I$,
and put $h=n-|I|\ge n/2$. For a set $S$ of $t$ missing rows a failed
Rado test would put all assigned choices from these rows in a flat $F$
of rank $n-h+t-1$ containing $I$.

If $t\le n/4$, each such row has at least $h-t+1-(n-m)\ge n/5$
packed occurrences outside $F$ for large $n$. The number of tests is
at most $n^{3t}$, choosing $S$ and $t-1$ elements spanning $F$ over $I$.
Failure for each costs at most $\exp(-nt/(5u))$ in probability.
For $t>n/4$ use \eqref{eq:largeflat}. With its notation
$b\ge h-t+1$, so at most $b$ missing rows lie outside $S$.
There are $n^{O(b)}$ tests for each $b$, by specifying these omitted
rows and the flat as above. Failure has probability at most
$\exp(-nb/(16u))$. Both sums are $o(1/u)$ since $n/u\gg\log n$.
Therefore every additional column can be filled at once. The cores
are disjoint and the new choices use only packed occurrences, each
assigned to one column. This proves Theorem~\ref{th:both}.

\section{Independent random subsets of the rows}\label{sec:masks}
The prescribed-row method also works when only a small part of each row
is to be placed. A useful feature is that deletions can be specified
after the subsets have been seen.

\begin{theorem}\label{index:theorem-5004}\label{th:mask}
Take $n$ common bases of size $n$ in $q\le n$ targets. Independently
sample a uniform $q$-subset $R_i$ of each row. Put
\[
             d_0=\left\lceil C n\sqrt{\frac{\log n}{q}}\right\rceil
\]
and suppose $d_0\le n$. For any fixed order the first $n-d_0$ sampled
rows can be placed irrevocably into $q$ independent columns, with
failure probability $o(1)$ over the samples and the rule.

With probability $1-o(1)$ over the samples, for every
$F\subseteq\bigcup R_i$ and every $d_0\le h\le n$, there is an
arrangement of all the $R_i$ into the $q$ columns in which the entries
outside $F$ have rank at least
\[
 n-h-16\frac{|F|}{q}\log(n/h)-C'\log n
\]
in every column. This arrangement may depend on $F$ and $h$.
\end{theorem}
\begin{proof}
We give the changes to Section~\ref{sec:rows}. Put
$\sigma=q/n$, $l=\log n$, $X=\sqrt{nl/\sigma}$ and $D=KX$.
Retain live bases of the full $n$-element rows at the $q$ columns.
With $A_x$ counting live columns and $B_{ij}$ counting common members
of two full live bases, the controls are
\begin{equation}\label{eq:maskcontrols}
 E_d=\max_x|A_x/\sigma-d|\le D,\qquad
 B_{ij}\ge (1-HX/d)d^2/n.
\end{equation}

\emph{Sampling the graph.}
Reveal the current sample only at its step. Put $b=\sigma d$.
Except with conditional probability $n^{-60}$ the sampled graph has
row degrees $c_j=b(1\pm C_1\sqrt{l/b})$ on the target side and
pair intersections at least
\[
 (1-HX/d-C_1 X/d)b^2/q .
\]
Indeed the means are $b$ and $\sigma B_{ij}$, respectively, and the
hypergeometric lower tail at mean $(1-HX/d)b^2/q$ gives the latter
bound since $X/d=\sqrt{ql}/b$. Use a union bound, and on failure stop
with no update. Normalize each target row by its own $c_j$. The resulting
matrix $V$ has column sum errors at most
\[
 \delta_d\le E_d/d+O(\sqrt{l/b}),
\]
because a sampled occurrence retains all its original neighbours.
Moreover $VV^{\mathsf T}$ is entrywise at least
$(1-O_H(X/d))J_q$, also on the diagonal. The proof of
Lemma~\ref{lem:flow} applies verbatim with edge capacity $\theta V_{jx}$
and $\lambda=O_{K,H}(\sqrt{X/d})$. This gives a corrected matrix at
norm distance at most $1/2$ from $J_q$.

Use the distribution of Lemma~\ref{lem:inverse} with $U=q$. Its size
requirement holds since $b\ge C\sqrt{q l}$ and $\sqrt q/\log^2 q$
tends to infinity. A specified original live edge has probability,
before revealing the sample, of the form
\[
 \frac{1\pm\alpha_d}{d},\qquad
 \alpha_d\le E_d/d+
 O_{K,H}\left(\frac{X}{d}\sqrt{X/d}+\sqrt{l/b}\right)\le2D/d .
\]
Indeed membership has probability $\sigma$ and the conditional edge
weight is $(1\pm\theta)/c_j$ on good samples. The negligible discarded
mass is absorbed. If the step is frozen on a bad sample, the drift
formulas for an executed step gain at most $O(n^{-50})$ in unconditional
expectation, since the deterministic changes of scale are then omitted.

\emph{Fluctuations.}
For the deletion count $Z$ of an occurrence there are at most $2b$
candidate edges. For $a$ specified disjoint edges the probability their
right endpoints are sampled is at most $\sigma^a$.
The proof of Lemma~\ref{lem:inverse} uses a product-weighted law with
constant gap and maximum entry $O(1/b)$. Thus by
Lemma~\ref{lem:switch} it gives a conditional joint bound $(C_2/b)^a$
up to $a_0=\lfloor c b/\log q\rfloor$. Consequently
\[
 \E\binom Za\le(C_3\sigma)^a/a!\qquad (1\le a\le a_0).
\]
As $\log a_0\ge(\log q)/3$ for large $q$, the bound at $a_0$ is
$\sigma\exp(-\Omega(b))$. Using $Z\le2b$ gives
$\E Z^2\exp(c'Z)=O(\sigma)$. In particular the conditional log moment
generating function of $(Z-\E Z)/\sigma$ is $O(t^2/\sigma)$ for
$|t|\le c''\sigma$. If the rank change is suppressed on a bad sample,
the centred change acquires a bounded term supported before centring
on an event of probability $n^{-60}$. The same estimate follows by
Cauchy--Schwarz after decreasing $c''$.

Apply \eqref{eq:rec} to $A_x/\sigma-d$ using these bounds. The noise
term becomes $M_d=O(\sqrt{dl/\sigma}+l/\sigma)=O(\sqrt{dl/\sigma})$.
The bias numerator $b_d$ in \eqref{eq:individual} may be taken to be
\[
 C_{K,H}X\sqrt{X/d}+C_4\sqrt{dl/\sigma}.
\]
Here $C_4$ is absolute, since it comes from the absolute degree concentration
constant and the bounded factor $1/(1-10\lambda)$. Thus
$\sum_{r>d}\sqrt{rl/\sigma}/r=O(X)$ with an absolute constant.
For pairs the centred increments have the same bounds as before with
$N=n$ (a frozen step contributes zero, and the possible change of
denominator is suppressed with negligible probability). Their noise
is $O(\sqrt{nl}/d+nl/d^2)$. The proof of \eqref{eq:closed} and the
last-crossing argument now give \eqref{eq:maskcontrols}, choosing
$K,H,C$ in that order. This proves the fixed-order assertion.

\emph{Deletions chosen after sampling.}
Take an independent uniform order of the rows. With probability $1-o(1)$
over the samples the conditional success probability over order and
matchings exceeds $3/4$. Fix any such samples, then fix $F,h$ and
put $f_i=|R_i\cap F|$. At step $j+1$ in order $\pi$, the conditional
probability of a hit in a given column is at most
$2f_{\pi(j+1)}/(\sigma(n-j))$, using zero increments after stopping.
This uses the upper edge weight after the sample is known. The sum of
these bounds for $0\le j<n-h$ has expectation over the order at most
$2(|F|/q)\log(n/h)$. With probability at least $3/4$ it is at most
four times this quantity. Given any such order, exponentiating the
zero-one hits at parameter one shows that simultaneously in all columns
their numbers are at most twice the sum of the bounds plus $4\log n$
except with probability $o(1)$, since $1+(\e-1)p\le\exp(2p)$.
This event intersects success. Delete the hits from the independent
prefix and arrange the last $h$ rows arbitrarily. The condition on the
samples was independent of $F,h$.
\end{proof}

\needspace{15\baselineskip}
\section{The twofold problem}
Consider two rounds of Theorem~\ref{th:interval}. Remove $s$ columns
from each, with disjoint sets of column indices in the two rounds.
Write $A$ for the union of the cores at the removed positions and $B$
for the union of the completions at the retained positions. The remaining
$2n$ transversal bases use $x$ precisely
\[
             2-\ind_A(x)+\ind_B(x)
\]
times. Both sets have the same size in each row, at most $2s$. Thus
the twofold problem in this construction amounts to matching two small
sets in each row. The choices of the completions are coupled by the
independence constraints in the columns.

\begin{research}\label{index:research-5003}
For every $n$ bases of a rank-$n$ matroid, can one choose $2n$
transversal bases in which each labelled occurrence appears exactly twice?

\end{research}

\begingroup
\let\rk\undefined
\newcommand{\rk}{\operatorname{rk}}
\let\cl\undefined
\newcommand{\cl}{\operatorname{cl}}
\let\prf\undefined
\newcommand{\prf}[1]{\hyperref[#1]{proof}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{II. Components of the failure locus}}\begin{center}\large\bfseries II. Components of the failure locus\end{center}\nopagebreak\label{partII}

\section{Introduction}

Rota's basis conjecture asks whether one can permute each of $n$
bases of an $n$-dimensional space so that the columns are also
bases~\cite{HR}. Allow the rows to be dependent, retaining nonzero
entries. There are now two immediate ways to force failure. A basis
can use only one entry from a line, and it must use at least one
entry outside any given hyperplane. These two obstructions account
for an entire range of codimensions.

Let $V$ be an $n$-dimensional vector space over an algebraically closed
field, $E=[n]\times[n]$ the set of labels, $N=n^2$, and
$X=(V\setminus\{0\})^E$. For $I\subseteq E$, write $A_I$ for the matrix
of its vectors. Let $Y\subset X$ consist of the arrays for which
every choice of row permutations has a singular column. This is closed,
since for each choice the product of the column determinants vanishes.

\begin{maintheorem}\label{index:maintheorem-5005}\label{th:geo}
For all sufficiently large $n$, the irreducible components of $Y$
of codimension at most $5N/4$ are exactly the following varieties,
one for each indicated set of labels.
\[
\begin{array}{lll}
\toprule
\text{Condition}&\text{Number of labels}&\text{Codimension in }X\\
\midrule
\rk A_I\le n-1 & |I|=N-n+1 & N-2n+2\\
\rk A_I\le1   & |I|=n+1   & N-n\\
\bottomrule
\end{array}
\]
In particular, $\operatorname{codim}_X Y=N-2n+2$.
On the open set of $n$ basis rows, every failure component has
codimension greater than $5N/4$.
\end{maintheorem}

\setcounter{tocdepth}{1}

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
Failure components & Theorem~\ref{th:geo}, \prf{sec:geo}. The lower bound $>5N/4$ holds whenever the entries can be partitioned into bases.\\
Finite fields & Corollary~\ref{cor:finite}, \prf{pr:finite}. Leading term for any number of required basis rows short of $n$.\\
Arbitrary fields & Theorem~\ref{th:test}, \prf{sec:count}. A bound on the dimension of a sum of tensor spaces suffices.\\
Full circuits & Lemma~\ref{lem:dense}, \prf{sec:dense}. A large family forces many independent relations in one hyperplane.\\
Short circuits & Lemmas~\ref{lem:short} and~\ref{lem:marks}. A schedule with boundedly many fixed entries per column.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{A criterion for a single array}

We now work over any field $K$. A set of labels is \emph{rainbow} if it
meets each row at most once. A circuit is a minimally dependent set
of labels. For each rainbow circuit $C$ choose its nonzero relation
$v_C\in K^E$, extended by zero off $C$, and put
$F_C=\langle A_e:e\in C\rangle\subset V$. Define
\begin{equation}\label{eq:dimension}
 \mathcal D(A)=\sum_C K v_C\otimes F_C^\perp
       \ \subseteq\ K^E\otimes V^*,\qquad D(A)=\dim\mathcal D(A).
\end{equation}
Here $F_C^\perp$ denotes the annihilator. A circuit of length $m$
contributes $n-m+1$ dimensions before intersections with the other
summands. A full circuit has length $n$ and contributes just one
tensor direction. Its second factor identifies a hyperplane.

\begin{maintheorem}\label{index:maintheorem-5006}\label{th:test}
For all sufficiently large $n$, suppose $D(A)\le5n^2/4$.
The rows can be permuted to give basis columns if and only if each
line contains at most $n$ entries and each hyperplane misses at least
$n$ entries. The rows need only consist of nonzero vectors.
\end{maintheorem}

The restrictions on lines and hyperplanes are the two extreme
nontrivial ranks in Edmonds' criterion for partition into independent
sets~\cite{Ed}. The theorem imposes the additional rainbow condition
on each part. Sauermann~\cite{Sau} proves that independent uniform
random basis rows over a finite field admit the required permutations
with high probability. Theorem~\ref{th:geo} instead concerns the
dimensions of individual algebraic families and includes dependent
rows. Neither the field nor a distribution of the entries enters the
cutoff on $n$.

\subsection{Why keep the annihilators?}

For a set of full circuits, counting just the dimension of their
relation space can yield at most $N$. There is a second contribution
when two full circuits through a label span different hyperplanes.
Delete all circuits through that label. In the tensor space the loss
of dimension is at least two, as projection to the deleted label
shows. The proportion of words lost can be kept small as long as
there are many such labels. Once relatively few labels see different
hyperplanes, many words must span a single hyperplane. We then require
one vector outside that hyperplane in each column. Passing to the
quotient by its normal removes a large subspace from
\eqref{eq:dimension}, leaving enough freedom to avoid all remaining
circuits.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.90cm,y=.72cm,font=\small,>=Stealth]
\definecolor{pine}{RGB}{0,100,93}
\definecolor{wine}{RGB}{154,52,51}
\foreach \k in {0,...,3}{
 \draw[black!32] (0,-\k) -- (4,-\k);
 \foreach \j in {0,...,4}\fill[black!44] (\j,-\k) circle(1.65pt);
}
\draw[pine,very thick] (0,0)--(2,-1)--(1,-2)--(3,-3);
\draw[wine,very thick,dashed] (4,0)--(2,-1)--(3,-2)--(2,-3);
\fill (2,-1) circle(2.2pt) node[above=4pt] {$x$};
\node[above,pine] at (0,0) {$C$};
\node[above,wine] at (4,0) {$C'$};
\node at (2,-3.7) {two full words};
\draw[->,thick] (4.45,-1.5)--node[above] {$\pi_x$}(6,-1.5);
\draw[->,pine,very thick] (6.4,-2.7)--(7.2,-.3) node[above] {$v_C(x)u_C$};
\draw[->,wine,very thick,dashed] (6.4,-2.7)--(9,-2) node[right] {$v_{C'}(x)u_{C'}$};
\node at (8.1,-3.7) {independent in $V^*$};
\draw[black!40] (11.5,.65)--(11.5,-3.2);
\foreach \k in {0,...,3}{
 \draw[black!28] (12.2,-\k)--(16.2,-\k);
 \foreach \j in {0,...,4}\fill[black!45] (12.2+\j,-\k) circle(1.65pt);
}
\draw[MidnightBlue,very thick] (13.2,0)--(15.2,-1)--(13.2,-2)--(12.2,-3);
\draw[MidnightBlue,very thick,densely dotted] (14.2,0)--(12.2,-1)--(14.2,-2)--(15.2,-3);
\draw[black,thick] (14,-1.2)--(14.4,-.8) (14,-.8)--(14.4,-1.2);
\node at (14.2,-3.7) {words avoiding $x$};
\end{tikzpicture}
\caption{The projection $\pi_x$ evaluates a relation in its $x$ coordinate.
A normal $u_C$ spans $F_C^\perp$. When $F_C\ne F_{C'}$, two independent
directions disappear on deleting $x$. All surviving tensors lie in
$\ker\pi_x$. The rows are drawn schematically.}
\label{fig:delete}
\end{figure}

\section{Full circuits and their hyperplanes}\label{sec:dense}

We use two support counts. All the vectors under consideration have
nonzero coefficients at every label of their support.

\begin{lemma}\label{index:lemma-5006}\label{lem:support}
Suppose vectors in a $d$-dimensional subspace have distinct supports
of size $m\ge1$. Their number is at most $\binom{d+m-1}{m}$.
If each support uses one label from each of $m$ specified rows,
the number is at most
\begin{equation}\label{eq:branch}
             \left(1+\frac{d-1}{m}\right)^m
\end{equation}
when $d>0$.
\end{lemma}
\begin{proof}
For each support multiply its $m$ coordinate functions. On the given
vectors these homogeneous polynomials have diagonal evaluation matrix
with nonzero diagonal. Count formal monomials on the subspace.

For the second assertion split at the first row. If $q$ labels occur,
projection to that row has rank $q$ on the span. In a branch with
one fixed label the dimension is at most $d-q+1$. Deleting the first
coordinate row cannot increase this dimension. Induction, starting
with the bound $d$ at $m=1$, gives a bound by the largest product
of $m$ positive integers of sum at most $d+m-1$. Apply the
arithmetic--geometric mean inequality.
\end{proof}

For a family $\mathcal A$ of full circuits let $D(\mathcal A)$
denote the dimension in~\eqref{eq:dimension} using only its members.
It is at least the dimension of their relation span. Indeed, independent
first factors give independent tensors for any nonzero second factors.

\begin{lemma}\label{index:lemma-5007}\label{lem:dense}
For sufficiently large $n$, suppose $|\mathcal A|\ge n^{n-12}$ and
$D(\mathcal A)\le5N/4$. There is a hyperplane $H$ such that
\begin{equation}\label{eq:large}
  \dim\langle v_C:C\in\mathcal A,\ F_C=H\rangle > 0.68N.
\end{equation}
\end{lemma}
\begin{proof}
Start with the given family. At step $j$, call a remaining label
multiple if the circuits still present through it span at least two
different hyperplanes. As long as there are at least
$0.95(N-j)$ multiple labels, delete a multiple label of least
frequency among them, together with all circuits using it. Each
surviving circuit has $n$ labels. Thus the fraction deleted at
step $j$ is at most $n/(0.95(N-j))$. Each step decreases the
tensor dimension by at least two, by the projection in
Figure~\ref{fig:delete}.

For $a\le\lfloor0.30N\rfloor$ completed steps the surviving family
$\mathcal A_a$ satisfies
\[
 \begin{split}
 |\mathcal A_a|
 &\ge n^{n-12}\prod_{j<a}\left(1-\frac{n}{0.95(N-j)}\right),\\
 |\mathcal A_a|^{1/n}
 &\ge (1-o(1))n(1-a/N)^{1/0.95}.
 \end{split}
\]
Indeed the sum of the squared fractions is bounded, and the sum of
the fractions is $(n/0.95)\log(N/(N-a))+O(1/n)$, uniformly in $a$.
By~\eqref{eq:branch} the remaining relation span has dimension at least
$n(|\mathcal A_a|^{1/n}-1)+1$.
At $a=\lfloor0.30N\rfloor$ this and the $2a$ lost dimensions would give
\[
  D(\mathcal A)\ \ge\
  \bigl(0.60+0.70^{1/0.95}-o(1)\bigr)N>5N/4.
\]
The procedure therefore stops earlier.

At the stopping time the words using only multiple labels number at
most $(0.95(N-a)/n)^n$, by multiplying the row sizes. This is an
exponentially small fraction of the surviving family, since
$0.70^{1/0.95-1}>0.95$. Some nonmultiple label lies in at least
$|\mathcal A_a|/(2N)$ words. They all span the same hyperplane.
Applying~\eqref{eq:branch} to these words gives dimension at least
$(0.70^{1/0.95}-o(1))N>0.68N$.
\end{proof}

\section{Scheduling the short circuits}

Put $s=\lceil\log n\rceil$, using natural logarithms. Write $T$ for
the span of the relations of rainbow circuits of size at most $s$,
and $t=\dim T$. Since $T\subseteq\ker A$, the classes of the label
vectors in $K^E/T$ are nonzero. Denote them by $p_e$.
Parallel classes among the $p_e$ are contained in parallel classes
of the physical vectors $A_e$.

A partial placement fixes some labels in distinct cells of their own
rows. We call these the marked labels. We seek a placement which
excludes every short circuit under \emph{every} permutation of the
unmarked labels in the remaining cells of each row.

\begin{lemma}\label{index:lemma-5008}\label{lem:short}
Assume every physical line contains at most $n$ entries and $t\le1.26n$.
For sufficiently large $n$ one can mark at most $3n$ labels, at most
four per column, and exclude every circuit of size at most $s$.
\end{lemma}
\begin{proof}
Choose an ordered basis among the $p_e$ and group labels by the first
nonzero coordinate of $p_e$. There are $N-t$ groups, since each
basis vector occurs. Thus
\begin{equation}\label{eq:mass}
               \sum_L (|L|-1)=t .
\end{equation}
Distinct first coordinates in a column imply independence in the
quotient, which excludes all short circuit relations.

If all groups have size at most $n$, mark the nonsingleton groups.
Their total size is at most $2t$. Form the bipartite multigraph of
rows against these groups, with one edge per mark. Its maximum degree
is at most $n$. A proper $n$-edge-colouring assigns columns to
marks. We can make the sizes of colour classes differ by at most
one. Indeed, if two sizes differ by at least two, switch an alternating
path with an extra edge of the larger colour, decreasing the sum of
squares. This proves the assertion in this case.

There can be only one group of size greater than $n$. Write its size
as $h=n+k$, and denote the group by $L$. We will put two of its labels
in each of $k$ columns, and one in each remaining column.
The two labels in a double column must come from different rows and
be nonparallel in the quotient. For any such pair, cancel its common
first coordinate by a linear combination with both coefficients
nonzero. Reserve the first nonzero coordinate of the resulting vector.
No other label in that column may lead there. This ensures independence
by an elementary column operation.

Mark the other nonsingleton groups, of total size at most
$2(t-h+1)$. In addition, each double column may require marking
one singleton at its reserved coordinate. The number $M$ of marks
outside $L$ consequently satisfies
\begin{equation}\label{eq:extras}
  M\le M_0=2(t-h+1)+k\le0.52n-k+2,\qquad k\le0.26n+1.
\end{equation}
Let $h_i$ count the labels of $L$ in row $i$, and $b_i$ its marks
in other nonsingleton groups. At most one row has $h_i+b_i\ge n-k$,
since
\[
  \sum_i(h_i+b_i)\le 1.52n-k+2<2(n-k).
\]
If there is such a row, require all $k$ pairs to meet it. It contains
at least $n-k-2(t-h+1)\ge0.48n+k-2$ labels of $L$, and its complement
contains at least $k$. Match across this cut, joining labels in
different quotient parallel classes. A vertex cover of size less than
$k$ would leave both sides nonempty and more than $n$ labels all in
one parallel class. K\H{o}nig's theorem supplies the pairs.
If there is no such row, equitably edge-colour the multigraph on
rows and quotient parallel classes of $L$ with $n$ colours.
The degrees are at most $n$, so its $k$ two-edge classes suffice.

Place the pairs and the single labels of $L$. Write $p_i'$ for the
number of pairs meeting row $i$. That row now has
$a_i=n-k-h_i+p_i'$ available single columns. Our choice gives
$b_i\le a_i$ in every row. The singleton marks at reserved coordinates
are now known. Write $m_i$ for the total number of outside marks
in row $i$, including $b_i$. We have
\[
 \sum_i(h_i+m_i)\le 1.52n+2 .
\]
If $m_i>a_i$ then $h_i+m_i>n-k$. There can be at most two such
rows, since $3(n-k)>1.52n+2$.

In such a row the pairs cannot all meet the row, because
$h_i+m_i\le n$. Thus $h_i+b_i<n-k$, by the requirement on the pairs, so
$n-h_i-b_i>k$.
First put all outside marks in distinct single columns, except for
the singleton marks in the at most two rows with $m_i>a_i$.
This is possible by Hall's theorem. The bounds for a single row hold by construction,
while any two rows together see all single columns and $M\le n-k$. For each of the exceptional rows independently place
its remaining singleton marks in its unoccupied cells. Each label
is forbidden in at most $k$ cells, and no cell forbids two labels,
so Hall's theorem applies again. Each single column now has at most
four marks, and each double column has at most four. The reserved
coordinate in a double column is free of other leading coordinates.
After the cancellation, the leading coordinates in every column
are distinct. The total number of marks is at most $h+M\le3n$.
\end{proof}

\begin{lemma}\label{index:lemma-5009}\label{lem:marks}
Suppose $t\le0.60n$ and at least $n$ entries lie outside a specified
hyperplane $H$. One can exclude all circuits of length at most $s$
and put an outside label in every column, using at most $3n$ marks
and at most four per column.
\end{lemma}
\begin{proof}
Choose the quotient basis first on the span of labels inside $H$,
then extend it by labels outside. Order the added basis elements
first. Every outside label has a nonzero added coordinate, since
the physical map factors through the quotient. Thus each leading
group lies on just one side. Mark the nonsingleton groups as before,
and add outside singletons as needed to reach at least $n$ outside
marks. There are at most $2t+n$ marks, and each group has size at
most $t+1\le n$.

Properly edge-colour the marked graph on rows and leading groups.
Balance the outside counts first. In a two-colour component the
difference between them is at most one in absolute value. Only
endpoints on the group side can contribute, and if both endpoints
are there their edge colours differ. Hence switching components
balances the outside counts, so every colour has at least one.
Now minimize the sum of squared total sizes subject to this last
condition. If some colour has at least five marks, another has at
most two. There are at least three alternating paths with an extra
edge of the larger colour. If it has only one outside mark, avoid
the path containing it. Otherwise any of the paths can lose at
most one outside mark. The switch preserves coverage and decreases
the objective, a contradiction.
\end{proof}

\section{Counting after the placements}\label{sec:count}

\begin{lemma}\label{index:lemma-5010}\label{lem:prob}
Fix at most $3n$ marks with at most four in each column, and permute
each row independently and uniformly on its remaining cells. In a
specified column the probability of seeing a given rainbow set of
$m$ labels is at most $n^{8-m}$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
An impossible prescription has probability zero. Otherwise at least
$m-4$ entries have to be chosen in free cells. A contributing row
with $a$ marks costs a factor $n/(n-a)$ relative to probability
$1/n$, and $a\le n-1$. Under a total budget of $3n$, convexity of
$-\log(1-a/n)$ maximizes the product by filling three rows to
$n-1$ and putting three marks in a fourth. Thus the factor is at most
$n^3 n/(n-3)\le n^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:test}]
Necessity follows by counting entries in each basis. Suppose both
conditions hold. Independent first factors in~\eqref{eq:dimension}
give a direct sum, so
\[
  (n-s+1)t\le D(A)\le5N/4.
\]
In particular $t\le1.26n$ for large $n$.

We first bound the probability of circuits with $s<m<n$ for
either schedule. The span of relations of length $m$ has dimension
$d_m\le 5N/(4(n-m+1))$. By Lemmas~\ref{lem:support}
and~\ref{lem:prob}, the expected number of occurrences in the
whole array at that length is at most
\begin{equation}\label{eq:intermediate}
 n^9\binom{d_m+m-1}{m}n^{-m}
 \ \le\ n^9\left(\frac{\mathrm e}{n}
                 +\frac{5\mathrm e n}{4m(n-m+1)}\right)^m .
\end{equation}
For $m\le n/2$ the parentheses are $O(1/m)$, and the sum starting
at $s+1$ is $o(1)$. For $n/2<m\le n-16$ they are less than $1/2$
for large $n$. In the last fifteen lengths below $n$ use the row
bound~\eqref{eq:branch} instead. The contribution is at most
\[
 n^9\binom nm \left(\frac1n+\frac{5n}{4m(n-m+1)}\right)^m
 \le n^{24}(0.7)^m
\]
for large $n$. Thus all intermediate lengths together cost $o(1)$.

If fewer than $n^{n-12}$ full circuits occur in the input, apply
Lemma~\ref{lem:short}. Lemma~\ref{lem:prob} gives expected full circuit count at most $n^{-3}$. With positive
probability no circuit occurs.

Otherwise Lemma~\ref{lem:dense} gives a hyperplane $H$.
Let $u$ span $H^\perp$. Under the map induced by
$V^*\to V^*/Ku$, at least $0.68N$ dimensions of $\mathcal D(A)$
vanish. Its image has dimension at most $0.57N$. Each short
circuit loses at most one dimension in its second factor, whence
\[
                 (n-s)t\le0.57N .
\]
Apply Lemma~\ref{lem:marks}. A full circuit in a column must now span
a hyperplane different from $H$. Each such circuit has nonzero
second factor after projection. Their relations therefore span
dimension at most $0.57N$. By~\eqref{eq:branch} and
Lemma~\ref{lem:prob} the expected number of their occurrences is at most
\[
              n^9(1/n+0.57)^n=o(1).
\]
Again the total expected number of circuits is less than one.
\end{proof}

\section{The failure locus}\label{sec:geo}

\begin{proposition}\label{index:proposition-5001}\label{prop:conormal}
Let $Z$ be an irreducible closed subvariety of $X$ and $A$ its
generic array over $K=K(Z)$. Then $D(A)\le\operatorname{codim}_X Z$.
\end{proposition}
\begin{proof}
Take a rainbow circuit $C$ of size $m$ at the generic point.
The map $A_C:K^C\to V_K$ has rank $m-1$ and every maximal minor
vanishes on $Z$. A tangent variation $B$ must therefore satisfy
\[
                     B_C v_C\in F_C .
\]
Indeed choose bases in the domain and codomain giving an identity
block of order $m-1$ and zeros elsewhere. The minors containing
this block have differentials given by the entries of the last
column below the block. This argument at a matrix over $K$ is
valid in every characteristic. Consequently every tensor in
$K v_C\otimes F_C^\perp$ annihilates the tangent space. Here
$\langle v\otimes u,B\rangle=u(Bv)$. Summing gives the assertion
because the reduced variety is generically smooth over the
algebraically closed ground field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:geo}]
Let $Z$ be a component in the stated range. By
Proposition~\ref{prop:conormal} and Theorem~\ref{th:test}, the generic
array has $n+1$ entries on one line or $N-n+1$ entries in one
hyperplane. Thus $Z$ lies in a listed determinantal variety.
Conversely each listed variety is contained in $Y$ by the capacity
of a basis on the corresponding subspace. These varieties are
irreducible. Indeed matrices of rank at most $r$ factor through
a space of dimension $r$, and the nonzero-column condition is open.
For $h$ specified entries the rank-$r$ stratum has dimension
$r(n-r)+rh$ in those coordinates, by choosing the span and then
its spanning list. This gives codimension $(n-r)(h-r)$ and the
displayed values.

No two listed varieties contain one another. On a prescribed
hyperplane locus choose the entries in general position in the
hyperplane and the rest general in $V$. A different set of the
same size contains an outside vector and at least $n-1$ of the
inside vectors. There are no parallel entries. On a prescribed line
locus take the remaining entries general. A different set of $n+1$
entries does not lie on a line, and every set of $N-n+1$ entries
contains $n$ of the general vectors for large $n$. Any component
containing a listed variety is within the codimension range and
so must itself be listed. This proves the classification.

On any open set where the entries can be partitioned into $n$
ordinary bases both capacity failures are impossible. Such a set
is open by the determinant test over finitely many partitions.
Intersecting with this open set preserves codimension for the
components that meet it, in particular for basis rows.
\end{proof}

\begin{corollary}\label{index:corollary-5007}\label{cor:finite}
For sufficiently large $n$, require $p$ specified rows to be bases,
$0\le p<n$. In this open
set the minimum failure codimension is still $N-2n+2$. The number
of components attaining it is
\[
       c_{n,p}=\sum_{j=0}^{p}(-1)^j\binom pj\binom{N-nj}{n-1}.
\]
For fixed sufficiently large $n$, as $q$ ranges over prime powers
tending to infinity, sample independent uniform nonzero entries
in $\mathbb F_q^n$ subject to those basis conditions. The
failure probability is
\[
 \left(c_{n,p}+O_n(q^{-1})\right)q^{-(N-2n+2)}.
\]
For independent uniform basis rows the probability is
$O_n(q^{-\lfloor5N/4\rfloor-1})$.
\end{corollary}
\begin{proof}\label{pr:finite}
A hyperplane component meets the open set exactly when the $n-1$
labels outside its defining list meet every required row.
Necessity is immediate, and sufficiency follows by general position
inside and outside the hyperplane. Inclusion--exclusion counts the
eligible lists. In particular $c_{n,0}=\binom{N}{n-1}$ and
$c_{n,n-1}=n^{n-1}$.
For a fixed eligible set of $N-n+1$ labels, sum over the
$(q^n-1)/(q-1)$ hyperplanes. In one hyperplane the probability
per entry is $(q^{n-1}-1)/(q^n-1)$, and conditional on membership
the entries span it with probability $1-O_n(q^{-1})$. This gives
the leading term for one set. Imposing the open conditions only
removes lower-dimensional subvarieties from the eligible loci. Distinct such loci meet in strictly
smaller dimension. For fixed $n$ the defining equations of failure
and of the listed loci have bounded number and degree independently
of the field. The same holds after imposing an open condition,
using an auxiliary inverse for a nonvanishing polynomial on each
of finitely many charts. The elementary bound by degree times
$q^{\dim}$ for affine varieties~\cite{LR}, with the degree bound
from B\'ezout, therefore applies uniformly to the remaining loci
and intersections. The conditioning event has probability $1-O_n(q^{-1})$.
\end{proof}

\begin{research}\label{index:research-5004}
For every $\varepsilon>0$ and all sufficiently large $n$, do the
same two types exhaust the components of codimension at most
$(2-\varepsilon)n^2$? The rank-two capacity obstruction on $2n+1$
labels has codimension $(n-2)(2n-1)$ and is contained in neither
type in general.
\end{research}

\par\endgroup

\par\bigskip\Needspace{6\baselineskip}\phantomsection\addcontentsline{toc}{section}{\protect\textsc{III. The sharp size of a move between arrangements}}\begin{center}\large\bfseries III. The sharp size of a move between arrangements\end{center}\nopagebreak\label{partIII}

\begingroup
\let\rk\undefined
\let\rk\undefined \newcommand{\rk}{\operatorname{rk}}
\let\cl\undefined
\let\cl\undefined \newcommand{\cl}{\operatorname{cl}}
\let\prf\undefined
\let\prf\undefined \newcommand{\prf}[1]{\hyperref[#1]{proof}}
\section{Introduction}

Arrange $n$ bases of a rank-$n$ matroid as the rows of a square.
The problem of Rota~\cite{HR} asks for a partition of the entries
into bases meeting each row once. For transversal matroids existence
follows from Davies and McDiarmid~\cite{DM}. Suppose the columns give
such a partition. How complicated can the relations among all
possible rainbow bases be?

Two arrangements are identified if they differ by a permutation
of the columns. More generally, an $m$-fold arrangement uses
each entry exactly $m$ times in $mn$ rainbow bases. A move on $p$
columns repartitions their multiset of entries into $p$ rainbow
bases. The girth is the smallest circuit size.

\begin{maintheorem}\label{index:maintheorem-7001}\label{th:change}
Let $n\ge13$ and $3\le g\le n-2$. For every
rank-$n$ transversal matroid of girth at least $g$ with $n$
disjoint basis rows, moves on at most $n-g+1$ columns connect
all $m$-fold arrangements for each integer $m\ge1$. The bound is
best possible for each such $n,g,m$. Without the girth condition
the sharp bound is $n$ for every $n\ge2$ and every $m\ge1$.
\end{maintheorem}

In fact, for partitions of a fixed subset into $k$ rainbow bases
the proof gives moves of size at most
$\max\{3,n-\min(g,k)+1\}$. The result applies whenever the
partitions exist. The distinction between using each element once
and allowing repeated demands already affects the answer in simple matroids.
For instance when $g=3$ the worst case for arrangements is $n-2$,
while arbitrary multiplicities can require $n-1$.

Use a distinct label for each entry, and let $\mathcal R$ be the
set of all rainbow bases on these labels. Over a field $K$ put
\[
  A=K[y_B:B\in\mathcal R],\qquad
  R=K\left[\prod_{e\in B}x_e:B\in\mathcal R\right].
\]
The map $A\to R$ substitutes the indicated monomial for $y_B$.
Give $y_B$ multidegree $\mathbf1_B$ and ordinary degree one. Write
$\beta_{i,b}=\dim_K\operatorname{Tor}_i^A(R,K)_b$. A fibre consists
of all monomials mapping to $x^b$. Thus the all-ones fibre describes
the partitions in Rota's question, while the algebra records every
possible multiplicity vector $b$.

A binomial is \emph{indispensable} if every binomial generating
set contains a scalar multiple of it.

\Needspace{6\baselineskip}
\begin{maintheorem}\label{index:maintheorem-7002}\label{th:degree}
For a rank-$n$ transversal matroid, $n\ge2$, partitioned into $n$
rows, the ideal of rainbow bases is generated in degrees at most
$n$. The full rainbow basis ring is normal. For every $n\ge2$
there are $n$ disjoint basis rows with basis columns and an
indispensable binomial of degree $n$. In the simple case the
sharp bound for $n\ge4$ is $n-1$.
\end{maintheorem}

The upper bound for the ideal comes from changing the assignment of labels to
slots along alternating cycles. For the lower bound one row
records a vertex on one side of a bipartite graph, and the other
rows record a single vacant slot on the opposite side.

\begin{maintheorem}\label{index:maintheorem-7003}\label{th:hom}
Let $\Delta$ be a finite simplicial complex on its $a\ge2$ vertices
with $m\ge1$ minimal nonfaces $N_1,\ldots,N_m$. Put $w=a+1$.
For every $n\ge\max\{5,a+m+1\}$ there is a transversal matroid $M$ on $n^2$
distinct elements arranged in an $n$ by $n$ square with basis rows
and basis columns, such that the following hold.
\begin{enumerate}
\item The full rainbow basis polytope has the integer decomposition
property and $R$ is normal.
\item In a degree $b$ of ordinary degree $a+m-1$ the squarefree
divisor complex is homotopy equivalent to $\Sigma^{m-1}\Delta$.
The fibre has exactly $\sum_j|N_j|$ monomials, all squarefree, and
\[
              \beta_{i,b}=\dim_K\widetilde H_{i-m}(\Delta;K).
\]
\item Every set of at most $n-w+1$ elements is independent, and
for every $D\subseteq E(M)$,
\[
       r(D)+r(E(M)\setminus D)-n
       \ \ge\ \min\{|D|,|E(M)\setminus D|,n-w+1\}.
\]
\end{enumerate}
\end{maintheorem}

\setcounter{tocdepth}{1}

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
Rota arrangements & Theorem~\ref{th:change}, \prf{sec:moves}. The sharp bound $n-g+1$ at every uniform multiplicity. Theorem~\ref{th:spread} treats unequal counts.\\
Sharp degree & Theorem~\ref{th:degree}, \prf{sec:degree}. A cycle of length $2n$ forces degree $n$. Corollary~\ref{cor:chord} gives a presentation-dependent bound. See also Proposition~\ref{prop:simple} for simple matroids.\\
Integral homology & Theorem~\ref{th:hom}, \prf{sec:hom}. At rank $11$, a fibre with $30$ monomials detects characteristic two.\\
Indispensable relations & Theorem~\ref{th:cycles}, \prf{sec:cycles}. Exponentially many relations of linear degree in a normal ring.\\
Rainbow spanning trees & Theorem~\ref{th:graphic}, \prf{sec:graphic}. A simple planar subcubic graph of rank $16\ell+3$ realizes every cycle of a graph with $2\ell$ bounded faces.\\
Bipartite graphs & Proposition~\ref{prop:face}, \prf{sec:face}. An entire edge configuration occurs on a coordinate face.\\
\bottomrule
\end{tabularx}
\end{center}

\begin{maintheorem}\label{index:maintheorem-7004}\label{th:cycles}
For every $\ell\ge1$ and $n\ge4\ell+1$ there is an array of
disjoint bases with basis columns in a rank-$n$ transversal matroid
as above, with the independence and connectivity bounds of
Theorem~\ref{th:hom} for $w=2\ell+2$. Its normal rainbow basis ring
has at least $2^{\ell+2}-\ell-4$ indispensable binomials,
at least $2^\ell$ of degrees between $\ell+2$ and $2\ell+2$.

\end{maintheorem}

For instance, taking $n=4\ell+4$ gives the exponential lower
bound while every set of at most $n/2+1$ elements is independent.
In the homology construction one can instead fix $\Delta$ and
let the girth approach the rank within an additive constant.

\begin{maintheorem}\label{index:maintheorem-7005}\label{th:graphic}
For every $\ell\ge1$ a simple connected planar graph of maximum
degree three and rank $16\ell+3$ admits an array of spanning trees
with spanning tree columns whose rainbow basis ring has the two
lower bounds on indispensable binomials in Theorem~\ref{th:cycles}.
Here different rows may use the same edge, with occurrences labelled.
\end{maintheorem}

\subsection{Relation to matroid toric ideals}

Laso\'n and Micha\l ek proved White's conjecture~\cite{White} for strongly base
orderable matroids~\cite{LM}. This includes the transversal
matroids in Theorems~\ref{th:degree}--\ref{th:cycles}.
Thus in the \emph{same} matroid the ideal for all bases is generated
by symmetric exchange quadrics, whereas the row restriction can
force relations of unbounded degree. The reduction to cubics
in~\cite{LM2} concerns all bases. Likewise the ordinary graphic
basis ideal is generated by quadrics~\cite{Bla}. The obstruction
here concerns the set of common bases with the row partition
matroid. All the fibres used to force relations are specified
explicitly. They need not have all-ones multidegree.

Bruns and Herzog~\cite{BH} realize arbitrary homotopy types for
normal semigroup rings. Our construction realizes suspensions in a
specific family of normal rings under simultaneous requirements on
the input bases and the connectivity of the ambient matroid. The
cycle argument uses the classical Lawrence construction~\cite{BPS}.
We give the fibre arguments directly, so both the homology and
the necessity of individual relations can be checked in the full
configuration.

\section{A bipartite graph on a face}\label{sec:face}

Let $B=(U,V,F)$ be a simple bipartite graph without isolated
vertices, with $U=\{0,\ldots,u-1\}$ and $|V|=v$. Write $\nu(B)$
for its maximum matching size. Its edge configuration consists of
the columns $\mathbf e_i+\mathbf e_j$ for $ij\in F$. We require
all their additive relations, including those in which a vertex
occurs many times.

\begin{proposition}\label{index:proposition-7001}\label{prop:face}
For $u,v\ge2$ and any $n\ge u+v-\nu(B)$, this edge configuration
occurs, with an integral inverse on homogeneous coordinates, on
a coordinate face of the rainbow basis polytope of $n$ disjoint
bases of a rank-$n$ transversal matroid. Its displayed columns
are bases. If $n\ge5$ the bounds in Theorem~\ref{th:hom}(3)
hold with $w=u$.
\end{proposition}
\begin{proof}
Take $u$ slots indexed by $U$. In row $i$, for $1\le i<u$, let
$a_i$ see just slot $i$ and $b_i$ just slot $0$. A further row
contains $d_j$ for $j\in V$, seeing precisely the neighbours of
$j$. These are their original slot sets. Add $t=n-u$ slots seen
by every symbol so far. In each of $t$ further rows put one
symbol $c_h$ seeing only new slot $h$. Complete each row to
length $n$ with distinct unrestricted symbols seeing all slots.
All elements are distinct, including those with equal slot sets.

The $d_j$ can be matched simultaneously. Use a maximum matching
of $B$ and assign its $v-\nu(B)\le t$ unmatched right vertices
to new slots. The other rows are bases as well. Index the columns
by the $n$ slots. Put $a_i$ in column $0$, $b_i$ in column $i$,
and $c_h$ in its own new column. Put each $d_j$ in the column
of its matched slot. Column $0$ can use all $a_i$ in their own
slots and any matched $d_j$ in slot $0$. An old column $i\ne0$
can use $b_i$ in slot $0$ and any matched $d_j$ in slot $i$.
If $d_j$ is in a new column, it can use any old neighbour, leaving
the new slot to $c_h$. Complete all columns with the unrestricted
entries of their rows.

Set the coordinates of all unrestricted fillers to zero. Each $c_h$
is now forced, so only the original slots remain available.
At most one $b_i$ can be used. With no $b_i$ the vacant slot is
$0$. With $b_i$ selected instead of $a_i$, the vacant slot is $i$.
Thus the rainbow bases on the face are indexed bijectively by the
edges $ij$ of $B$, with $d_j$ taking the vacancy $i$.

For degree $d$ and vertex margins $z$ the physical coordinates are
\begin{equation}\label{eq:physical}
 x_{a_i}=d-z_i,\quad x_{b_i}=z_i\ (i\ne0),\qquad
 x_{d_j}=z_j,\quad x_{c_h}=d.
\end{equation}
Recover $d$ from the sum in any row and $z_0$ from
$d-\sum_{i\in U\setminus\{0\}}z_i$. This proves the integral
identification. Every factorization of a face degree stays on
the face by nonnegativity.

A set of at most $t+1$ elements puts the $c_h$ present into
their private slots. At most one of the other elements then
needs an old slot, and each has one. The number of fillers is
$n^2-(2u-2+v+t)\ge n^2-3n+2\ge2n$ for $n\ge5$.
One side of every partition therefore spans. The rank of the
other is at least its size capped at $t+1$. This proves the
connectivity bound.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=.87cm,y=.78cm,>=Stealth]
\definecolor{fir}{RGB}{0,100,90}
\definecolor{rust}{RGB}{158,60,34}
\foreach \x/\titletext in {0/{vacancy $0$},9/{vacancy $2$}}{
 \begin{scope}[shift={(\x,0)}]
 \node at (3,1.05) {\titletext};
 \foreach \i in {0,1,2,3}{
 \draw[rounded corners=2pt,fill=black!4] (2*\i-.38,-2.45) rectangle (2*\i+.38,-1.77);
 \node at (2*\i,-2.11) {$\i$};}
 \foreach \i in {1,3}{
 \node at (2*\i,0) {$a_{\i}$};
 \draw[->,thick] (2*\i,-.32)--(2*\i,-1.68);}
 \end{scope}}
\node at (4,0) {$a_2$}; \draw[->,thick] (4,-.32)--(4,-1.68);
\node[fir] at (0,0) {$d_j$};
\draw[->,fir,very thick] (0,-.32)--(0,-1.68);
\draw[fir,densely dotted] (.23,-.25)--(3.68,-1.74);
\node[rust] at (13,0) {$b_2$};
\draw[->,rust,very thick] (12.8,-.28)--(9.27,-1.70);
\node[fir] at (9,0) {$d_j$};
\draw[->,fir,very thick] (9.2,-.28)--(12.73,-1.70);
\draw[fir,densely dotted] (9,-.32)--(9,-1.72);
\draw[->,thick] (6.8,-1)--(8.2,-1);
\node[above] at (7.5,-1) {$a_2\to b_2$};
\node[fir] at (3,-3.12) {edge $0j$};
\node[fir] at (12,-3.12) {edge $2j$};
\end{tikzpicture}
\caption{One row choice records the left endpoint. Here $d_j$
sees slots $0$ and $2$. Solid arrows give the selected matching
and the dotted segment is the unused option for $d_j$. The
intersection of arrows on the right has no vertex. Additional
slots are occupied by their forced elements on the face.}
\label{fig:edge}
\end{figure}

\section{The sharp degree bound}\label{sec:degree}

A move of size $h$ replaces $h$ rainbow bases by $h$ others with
the same total label counts. Connectivity by such moves in every
fibre is equivalent to generation by the corresponding binomials.
Indeed a path gives a telescoping sum of monomial multiples.
Conversely those multiples only give differences within connected
components of the fibre.

\begin{proposition}\label{index:proposition-7002}\label{prop:idp}
For a transversal matroid of rank $n$ presented on $n$ slots and
a partition into $n$ rows, the nonempty rainbow basis polytope
has the integer decomposition property.
\end{proposition}
\begin{proof}
For an integral point $x$ of the $k$th dilation, choose a fractional
decomposition of total weight $k$ and match each basis to the slots.
This gives a fractional assignment of $x_e$ copies of each label
to eligible slots with load $k$ at every slot. The assignment is
integral for some choice by bipartite matching integrality.
Draw one edge per copy from its row to its assigned slot.
The resulting $k$-regular bipartite multigraph decomposes into
$k$ perfect matchings. Each yields a rainbow basis, since no
two copies of a label can appear in the same matching.
Their sum is $x$. This proves saturation in the ambient integral
lattice of the homogeneous cone and hence normality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:degree} for unrestricted inputs]
Use a presentation on $n$ slots. For completeness, in any
presentation a minimum vertex cover of the incidence graph has
size $n$ by K\H{o}nig's theorem. If the cover consists of labels
$L$ and slots $J$, a maximum matching matches $L$ outside $J$
and uses all of $J$ for labels outside $L$. Keep just $J$ and
the partners of $L$ in this matching. Any matched set can retain
the assignment outside $L$ and use these private partners on $L$.
The reduction preserves the matroid. Proposition~\ref{prop:idp}
gives normality.

Choose a matching to the slots for every basis in each of two
factorizations of $x$. Record the integer table $f_{ej}$ counting
copies of $e$ sent to slot $j$. Both tables have row sums $x_e$
and slot sums $k$, and are supported on the presentation graph.
We first make the two tables equal.

Cancel common entries of the tables and direct the remaining edges
of the current table towards the slots and those of the target
towards the labels. The resulting directed multigraph is balanced.
Each directed simple cycle prescribes a change subtracting one
on alternate edges and adding one on the rest. This subtracts
from positive entries and reduces the distance to the target.
The number $h$ of subtractions is at most $n$.

To implement one such change select one current copy of each of
the $h$ edges to be removed. Keep just the $p\le h$ factors containing
these copies and change the assignments on the selected copies.
The $p$ factors still have exactly $p$ copies at every slot in
aggregate, and $p$ in each native row. Their new row-to-slot
multigraph is $p$-regular. Decomposing it into perfect matchings
as in Proposition~\ref{prop:idp} implements the change with at
most $h$ factors. A change only of witnesses can be made for free.

Once the tables agree, distinguish copies so that the two lists
are factorizations of the same labelled bipartite multigraph.
To install a target perfect matching, collect the current factors
containing its $n$ edges. Remove the target matching from this
collection and refactor the regular remainder. This uses at most
$n$ factors. Leave the installed matching fixed and continue.
This gives the asserted universal upper bound.

For sharpness apply Proposition~\ref{prop:face} to a cycle of
length $2n$ with $u=v=\nu(B)=n$. Take every vertex margin one.
The two alternating perfect matchings are the only
factorizations in degree $n$. The corresponding monomials are
coprime, so no move on fewer factors is possible. The difference
is indispensable, since any nonzero monomial multiple of a
generating binomial in that degree must join those two monomials
and hence has constant multiplier. This includes $n=2$.
\end{proof}

\begin{corollary}\label{index:corollary-7001}\label{cor:chord}
Let $2h$ be the maximum length of an induced cycle of the
label-to-slot presentation graph, with $h=0$ for a forest.
Degrees at most $\max\{3,h\}$ suffice.
\end{corollary}
\begin{proof}
An alternating cycle with a chord splits into two shorter even
cycles. Implement first the one adding a copy on the chord, then
the one subtracting that copy. All other subtractions were already
available, and induction reduces the first step of the proof to
induced cycles. At fixed table, forget the names on parallel
row-to-slot edges. The Birkhoff model theorem of Yamaguchi,
Ogawa and Takemura~\cite[Theorem 2.1]{YOT} connects factorizations
with these row-to-slot totals in degrees at most three. Each step
lifts by distributing the selected parallel edges to their new
positions. At the end transpositions between factors using the
same row-to-slot edge type restore the names, using degree two.
\end{proof}

\section{How many columns must change?}\label{sec:moves}

We refine the preceding argument. A squarefree degree $x$ means
$x_e\in\{0,1\}$ for each entry. A factorization of the all-ones
degree is a Rota arrangement with the order of columns forgotten.
In this section a move of size $p$ replaces at most $p$ columns,
using their entries with the same multiplicities.

Fix an alternating change on $h$ distinct slots as in the proof
of Theorem~\ref{th:degree}. In the current table choose one
labelled copy for each subtraction. The change sends the selected
copy at each of these slots to the next slot in cyclic order.
Call their set of slots $C$ and put $r=n-h$. If the selected
copies use fewer than $h$ factors we are done in size $h-1$.
Otherwise, for the next two lemmas, retain just the $h$ factors
they use. In this collection every slot and every row has load $h$.

\begin{lemma}\label{index:lemma-7001}\label{lem:hall}
Suppose $h\ge4$ and a change on the $h$ selected copies cannot be
implemented by moves of size at most $h-1$. There is a set of rows
$D$ containing all selected copies, and every unselected copy
in these rows is assigned outside $C$.
\end{lemma}
\begin{proof}
In the $h$-regular row-to-slot multigraph mark the $h$ selected
edges. If a perfect matching contains two marks, extend it to a
factorization by regularity. By the fixed-table argument of
Corollary~\ref{cor:chord} we can reach this factorization in
moves of size at most three. The selected copies then occupy at
most $h-1$ factors. The same conclusion follows if there is an
unmarked perfect matching, since the other $h-1$ factors contain
all marks.

Apply Hall's theorem to the unmarked edges. There are rows $D$
with unmarked neighbour set $J$ of size less than $|D|$. Counting
the unmarked edges out of $D$ gives
\[
       h|D|-h\ \le\ e_{\rm unmarked}(D,J)
          \ \le\ h|J|-|J\cap C|
          \ \le\ h(|D|-1).
\]
Equality forces all marks to come from $D$ and $J\cap C$ to be
empty.
\end{proof}

We say a change is implemented when the resulting factors admit
the specified new assignments of the labelled copies. This includes
a reassignment inside an unchanged factor. We distinguish copies
for bookkeeping, even allowing several copies of one label in
a cyclic change on distinct slots. At fixed table any two
factorizations are connected in size three, so the final grouping
is immaterial.

\begin{lemma}\label{index:lemma-7002}\label{lem:detour}
Under the hypotheses of Lemma~\ref{lem:hall}, let $y$ be an
unselected copy assigned at $v\in C$ whose row has at least two
copies assigned in $C$. Then $y$ has no other neighbour in $C$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:hall} the row of $y$ contains no selected copy.
Suppose $y$ can use $u\in C\setminus\{v\}$. First send $y$ from
$v$ to $u$ and advance the selected copies along the directed
segment from $u$ to $v$. Then return $y$ to $v$ and advance those
on the complementary segment. Both changes preserve the slot
loads. If the first segment has length $j$ the sizes are at most
$j+1$ and $h-j+1$.

Unless the slots are consecutive both sizes are below $h$. In
the consecutive case one change has size two and the other has
$h$ selected copies, including $y$. The other copy of its row
in $C$ is untouched and is unselected throughout. Therefore
Lemma~\ref{lem:hall} precludes an obstruction for this change of
size $h$, whichever change comes first. The two changes together
implement the original one.
\end{proof}

\begin{research}\label{index:research-7001}
Can the integral homology of a fibre of the rainbow basis ring be prescribed in a fixed homological degree while the underlying matroid is regular?
\end{research}

\begin{proposition}\label{index:proposition-7003}\label{prop:simple}
For a simple rank-$n$ transversal matroid, $n\ge4$, moves of size
at most $n-1$ connect every fibre. This bound is best possible
even for $n$ disjoint basis rows.
\end{proposition}
\begin{proof}
Suppose a change with $h=n$ cannot be implemented in size
$n-1$. Then $C$ is all the slots.
Lemma~\ref{lem:hall} forces one row to contain all selected copies.
By Lemma~\ref{lem:detour} every other copy sees only its assigned
slot. In a simple matroid two distinct elements cannot both have
the same unique slot. Thus for each slot all $n-1$ unselected
copies there are of one element and belong to a single row. Each
unselected row must therefore have size divisible by $n-1$ in
these factors, whereas its size is $n$. This contradiction proves
the upper bound. For the lower bound take a cycle of length $2n-2$
in Proposition~\ref{prop:face} with one extra slot. Every pair
is independent by the slot construction, and the two perfect
matchings still force degree $n-1$.
\end{proof}

\begin{lemma}\label{index:lemma-7003}\label{lem:outside}
Fix a list of label counts and an allowed move size $b\ge3$.
Suppose $h$ is the shortest length of a cyclic assignment change
that cannot be implemented with these moves, over all assignments
and factorizations of the list. Fix such a change on $C$.
\begin{enumerate}
\item An unselected label at a slot of $C$ sees at most one
other slot of $C$, necessarily a cyclic neighbour.
\item If an outside slot $x$ has an assigned label that can move to
$u\in C$, then at most three slots of $C$ have an unselected label
that can move to $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $h>b$. For a nonconsecutive option, the two-segment
argument of Lemma~\ref{lem:detour} gives two changes shorter than
$h$. Suppose an unselected label $y$ at $v$ can use both neighbours
$u,w$ in the cyclic order $u,v,w$. Exchange $y$ with the selected
label at $u$. Send $y$ from $u$ to $w$ and advance all selected
labels along the segment from $w$ back to $u$. Finally exchange
$y$ at $w$ with the original selected label at $v$. The three
lengths are $2,h-1,2$, proving (1).

For (2), let $v\ne u$ have an unselected label that can move to $x$.
Use the path $v\to x\to u$. Advance the labels on the path and
on the directed segment from $u$ to $v$. Return the two path
labels and advance the complementary segment. If the two segment
lengths are $j$ and $h-j$, the resulting changes have lengths
$j+2$ and $h-j+2$. If both segment lengths are at least three,
both changes are shorter than $h$.

Suppose $h\ge5$ and $v$ has cyclic distance two from $u$.
One change has length four and the other length $h$. The latter
uses the longer segment and $x$. Every interior slot of this
longer segment is nonconsecutive to $x$ in the new cycle.
An unselected label there that can move to $x$ would
reduce that change as well, by (1) applied to the new cycle
if it were obstructed. These labels
are still available if the four-slot change was made first, since
its two original cycle edges are on the other segment. Thus only
$u,v$ and the intermediate slot of the short segment can send
unselected labels to $x$. If no slot at distance two can do so,
only $u$ and its neighbours remain.

When $h=4$, suppose all four slots can send unselected labels
to $x$. Use the opposite $v$. Both new changes have length four.
Each has an interior slot of its original segment opposite $x$,
so both reduce by (1). At the second change the
unselected label on its segment is still available, since the
first reduction realizes precisely the required table. This is
again a contradiction.
\end{proof}

\begin{theorem}\label{index:theorem-7001}\label{th:spread}
Let $n\ge13$ and let a rank-$n$ transversal matroid of girth at
least $g\ge3$ be partitioned into $n$ rows. Consider a fibre of
$k$ rainbow bases with maximum label multiplicity $c$. Put
\[
 d=\left\lceil\frac{k-1}{c}\right\rceil .
\]
If $d\ge5$, moves of size at most
$\max\{3,n-g+1,n-d\}$ connect the fibre.
\end{theorem}
\begin{proof}
Call the stated bound $b$. Suppose that moves of size at most $b$
do not connect the fibre. The assignment-table argument and the
fixed-table part of Corollary~\ref{cor:chord} give a shortest
obstructed change as in Lemma~\ref{lem:outside}. We have
\[
           h>b,\qquad r=n-h\le\min\{g-2,d-1\}.
\]
All $k$ factors remain available throughout.

Call $(v,x)\in C\times([n]\setminus C)$ available if an unselected
copy at $v$ can move to $x$. Each outside slot has at least $d$
distinct labels. Any $r+1$ of them are independent, so their combined
neighbourhood meets $C$. Lemma~\ref{lem:outside}(2) gives at
least $r(h-3)$ unavailable pairs. At each $v\in C$, the $k-1$
unselected copies include at least $d$ distinct labels and therefore
have at least $r+1$ neighbours. At most three are in $C$ by part (1).
Thus at most two of the $r$ outside slots are unavailable from $v$,
giving
\begin{equation}\label{eq:allslots}
                       r(h-3)\le2h .
\end{equation}
This forces $r\le2$. Indeed for $4\le h\le9$ use $r\ge13-h$,
which contradicts the inequality, and for $h\ge10$ use
$3(h-3)>2h$. Consequently $h\ge11$ and at least $h-3r\ge5$
slots of $C$ have no available outside slot.

At any such slot $v$ the unselected labels can be divided into two
groups seeing only $v$ and its predecessor, or only $v$ and its
successor, respectively. If $g\ge4$ each group has at most two
distinct labels, contradicting $d\ge5$.

It remains to treat $g=3$. Now $b=n-2$, so $r\le1$, $k\ge n-1$
and $h-3r\ge9$. At each of the indicated slots at most $c$ unselected
copies see only their own slot, by simplicity. Thus in one direction
at least
\[
              \frac{k-1-c}{2}>\frac{3(k-1)}8>\frac k3
\]
copies can advance, since $d\ge5$ implies $4c<k-1$ and $k\ge12$.
We may reverse the change, starting with the resulting table and
reversing the selected edges. The unselected assignments are
unchanged and implementability is symmetric. Choose the direction
so that at least five slots each have more than $k/3$ substitutes
able to advance.

In any current factorization the options at a slot lie in distinct
factors. Among any three of the five slots two have a common
factor offering a substitute at both. Remove that pair of slots
and find a second pair among the other three. Use these four
substitutes and keep the original selections everywhere else.
The modified cycle uses at most $h-4+2\le n-2$ factors, so we can
advance it in one move. At each modified slot exchange the
advanced substitute with the original selected copy, which still
occupies that slot. Each exchange uses at most two factors. This
gives precisely the desired assignment and the final contradiction.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:change}]
With $m$ copies of each entry we have $k=mn$, $c=m$ and $d\ge n-1$,
so Theorem~\ref{th:spread} gives $n-g+1$. For a squarefree fibre
$d=k-1$. If $d<5$ the entire list already fits in the asserted
bound $\max\{3,n-\min(g,k)+1\}$. Without the girth hypothesis use
Theorem~\ref{th:degree}.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.88cm,y=.78cm,>=Stealth,font=\small]
\definecolor{deep}{RGB}{0,100,90}
\definecolor{redb}{RGB}{154,53,35}
\foreach \l/\j in {0/1,9/2}{
\begin{scope}[shift={(\l,0)}]
\foreach \i in {0,...,7} {
 \coordinate (p\i) at ({2.9+2.7*cos(180-45*\i)},{1.98*sin(180-45*\i)});
 \fill (p\i) circle(2pt);}
\coordinate (xx) at (2.9,0);
\fill[redb] (xx) circle(2.6pt);
\node[below] at (xx) {$x$};
\node[left] at (p0) {$u$};\node[right] at (p4) {$v$};
\ifnum\j=1
\foreach \i/\k in {0/1,1/2,2/3,3/4}
  \draw[->,deep,very thick,shorten >=2pt] (p\i)--(p\k);
\draw[black!35] (p4)--(p5)--(p6)--(p7)--(p0);
\draw[->,redb,very thick,dashed,shorten >=2pt] (p4)--(xx);
\draw[->,redb,very thick,dashed,shorten >=2pt] (xx)--(p0);
\else
\foreach \i/\k in {4/5,5/6,6/7,7/0}
  \draw[->,deep,very thick,shorten >=2pt] (p\i)--(p\k);
\draw[black!35] (p0)--(p1)--(p2)--(p3)--(p4);
\draw[->,redb,very thick,dashed,shorten >=2pt] (p0)--(xx);
\draw[->,redb,very thick,dashed,shorten >=2pt] (xx)--(p4);
\fi
\end{scope}}
\end{tikzpicture}
\caption{Splitting an eight-slot change into two six-slot changes.
The dashed arrows use two auxiliary labels. The first change
advances the upper segment and the second returns both auxiliary
labels while advancing the lower segment. The cycle slots form
the boundary. The slot $x$ lies outside their set.}
\end{figure}

\begin{proof}[Proof of sharpness in Theorem~\ref{th:change}]
Put $t=g-1$ and $d=n-t$. Use $d$ ordinary slots indexed cyclically
and $t$ additional slots. In each of $n$ rows place $t$ distinct
elements seeing just the set of additional slots. Every other
element also sees those $t$ slots. In each of the first $n-1$ rows
give the remaining $d$ elements the respective single ordinary
options $0,\ldots,d-1$. In the last row the remaining elements
$z_i$ have ordinary options $i,i+1$ modulo $d$. All elements are
distinct. Every row is a basis. Any $t$ elements are independent
and $t+1$ of the restricted elements form a circuit, so the
girth is $g$.

With $m$ copies of each entry, the $mnt$ restricted copies exhaust
the additional slots. Each ordinary slot receives $m(n-1)$ copies
from the first $n-1$ rows and must receive $m$ from the last row.
Write $s_i$ for the number of copies of $z_i$ sent to $i+1$.
The load equation $(m-s_i)+s_{i-1}=m$ makes all $s_i$ equal.
Every common value $0,\ldots,m$ occurs, since the resulting
row-to-slot multigraph is regular and decomposes into perfect
matchings. In each column containing $z_i$ its ordinary slot is
uniquely determined by the other entries, whose ordinary options
are fixed. A move changing the common value must therefore change
a column for every $z_i$. The last row meets each column once,
so at least $d$ columns must change together.

For unrestricted inputs take $t=0$, $d=n$ in the same construction,
omitting all additional slots. This proves the sharp lower bound
$n$ at every uniform multiplicity.
\end{proof}

\section{The divisor complex of a complete fibre}\label{sec:hom}

Let $\mathcal S$ be the semigroup of occurrence degrees of rainbow
bases, including the zero sum. The squarefree divisor complex at $b$
has faces
\[
             \mathcal D_b=
 \left\{D\subseteq\mathcal R:b-\sum_{B\in D}\mathbf1_B\in\mathcal S\right\}.
\]
Equivalently it consists of the subsets of supports of monomials
in the fibre. In degree $b$ the Koszul complex on the $y_B$ with
coefficients in $R$ has one basis vector for each such $D$, in
homological degree $|D|$. Multiplication by a generator gives
the ordinary signed deletion differential in this basis. Hence
\begin{equation}\label{eq:betti}
       \beta_{i,b}=\dim_K\widetilde H_{i-1}(\mathcal D_b;K).
\end{equation}
This is the squarefree divisor formula of Bruns and
Herzog~\cite{BH}. The same identification with augmented simplicial
chains holds over the integers.

\subsection{The incidence graph with two additional vertices}

Write $X=[a]$ and let $Y$ be a disjoint set indexed by $[m]$.
Join $i$ to $j$ when $i\in N_j$. Add $u_0$ to $X$ and $v_0$ to
$Y$, together with the edges
\[
  A_i=iv_0\quad(i\in X),\qquad C_j=u_0j\quad(j\in Y).
\]
Write $P_{ij}$ for the original incidence edges. The graph
$\widehat B$ has no edge $u_0v_0$. The two new vertices will
control the number of incidence edges in every factorization.
For a related use of bipartite graphs in the homology of monomial
ideals see Dalili and Kummini~\cite[Section 4]{DK}.

\begin{proof}[Proof of Theorem~\ref{th:hom}]
Use $u=a+1$ and $v=m+1$ with $u_0$ as slot $0$. The two
stars give a matching of size at least two. Thus
Propositions~\ref{prop:face} and~\ref{prop:idp} apply throughout the
stated range, and also for $n\ge5$ as small as $u+v-\nu(\widehat B)$. In the homogeneous coordinates $(d,z)$
of the face specify
\begin{equation}\label{eq:margin}
  d=a+m-1,\qquad z_i=1\ (i\in X\cup Y),\qquad
  z_{u_0}=m-1,\quad z_{v_0}=a-1.
\end{equation}
Equation~\eqref{eq:physical} determines $b$ in the full square.
The margins at $u_0,v_0$ require exactly $d-1$ star edges.
There is precisely one incidence edge. Using the edge names
also for variables, the entire fibre consists of
\begin{equation}\label{eq:mon}
       P_{ij}\prod_{h\ne i} A_h \prod_{k\ne j} C_k
                   \qquad (i\in N_j).
\end{equation}
The reverse inclusion follows from the margins. No off-face
variable can occur.

In the simplex on the support of each monomial, $P_{ij}$ is a
private vertex. Retract that simplex onto its nonempty opposite
face, fixing the face pointwise. These retractions agree on overlaps.
Identifying the remaining symbols with $X\cup Y$ leaves a complex
whose facets are the complements of the incidence edges. If $2^D$
denotes a simplex on $D$, put
\[
 L_j=\{\sigma\subseteq X:N_j\not\subseteq\sigma\},\qquad
 \mathcal C=\bigcup_{j=1}^m 2^{Y\setminus\{j\}}*L_j .
\]
This is exactly the remaining complex, and $\bigcap_j L_j=\Delta$.

For $m=1$ the formula is immediate. For $m\ge2$ the union of the
first $m-1$ terms is a cone with vertex $m$, and the last term
is a cone as well. Their intersection has the same form with
$Y\setminus\{m\}$ and $L_j\cap L_m$ for $j<m$. The union of two
contractible subcomplexes is homotopy equivalent to the suspension
of their intersection, by the homotopy pushout for subcomplex
inclusions. Here all intersections contain $\Delta$ on $X$.
Induction gives $\mathcal C\simeq\Sigma^{m-1}\Delta$.
Equation~\eqref{eq:betti} proves the Betti formula.
\end{proof}

\begin{corollary}\label{index:corollary-7002}\label{cor:torsion}
Every finite abelian group occurs as the integral torsion subgroup
of a divisor homology group of a normal rainbow basis ring as in
Theorem~\ref{th:hom}. For any prescribed nonempty finite set of
primes, a single multigraded Betti number can be made nonzero
exactly in those characteristics.
\end{corollary}
\begin{proof}
For each cyclic summand of order $q$ take the mapping cone of
a degree-$q$ map of circles. It has reduced integral homology
$\mathbb Z/q$ in dimension one and zero otherwise. Use a finite
simplicial model of their wedge, obtained for example by a simplicial
mapping cylinder followed by coning off its domain. Apply
Theorem~\ref{th:hom}. For the second assertion take $q$ to be
the product of the specified primes. The boundary map of degree
$q$ vanishes precisely in those characteristics. Use $i=m+1$.
\end{proof}

\begin{example}\label{ex:rp}
Take the six-vertex triangulation of the real projective plane
with facets
\[
             012,\ 013,\ 024,\ 035,\ 045,\ 
             125,\ 134,\ 145,\ 234,\ 235 .
\]
Every vertex link is a five-cycle, and the Euler characteristic
is one. Every pair is an edge, and no four vertices support all
four triangles. Thus the other ten triples are the minimal
nonfaces. We have $u=7$, $v=11$. In the incidence graph each original
left vertex has degree five and each nonface has degree three,
so Hall's inequality gives a matching saturating the six vertices.
Match $u_0$ to any remaining nonface. Thus we may take $n=11$,
with $121$ distinct elements, girth at least six and a face of
$30+6+10=46$ bases. The
degree-$15$ fibre has $30$ monomials. Its divisor complex has
$\widetilde H_{10}(-;\mathbb Z)=\mathbb Z/2$, and
\[
  \beta_{11,b}=\beta_{12,b}=
  \begin{cases}1&\operatorname{char} K=2,\\0&\text{otherwise}.\end{cases}
\]
The same fibre persists at every higher rank with the new forced
coordinates in~\eqref{eq:physical}.
\end{example}

\section{Cycles and indispensable relations}\label{sec:cycles}

For a simple connected graph $G$ with vertex set $U$ and edge
set $V$, let $B$ be its subdivision graph. Thus the right vertex
$e$ in $B$ is adjacent to the two endpoints of $e$ in $G$.
Use Proposition~\ref{prop:face}. For an orientation of $G$ with
edge $e$ going from $v_e$ to $u_e$, replace the $U$ coordinates
of an edge column by
\[
            z_U-\sum_{e\in V}z_e\mathbf e_{v_e}.
\]
The two choices for each $e$ now give the columns of
$\left(\begin{smallmatrix}D&0\\I&I\end{smallmatrix}\right)$,
where $D$ is the signed incidence matrix of $G$.
This is the Lawrence lifting of the signed incidence matrix, as
in~\cite{BPS}. We need the following direct consequence.

\begin{lemma}\label{index:lemma-7004}\label{lem:cycle}
Every simple cycle of length $d$ in $G$ gives an indispensable
binomial of degree $d$ in the full rainbow basis ring.
\end{lemma}
\begin{proof}
Give margin one to its $d$ vertices and $d$ edge labels, zero
to all other vertices of $B$, and take degree $d$. The fibre
consists precisely of the two alternating perfect matchings of
the subdivided cycle. Indeed no unused edge label can occur,
even for a chord joining two of the chosen vertices. The two
monomials are coprime. In a binomial generating set, a path
between them in this multidegree must have a step joining them
directly, since the fibre has only two monomials. Equivalently,
the graded part of the ideal is spanned by monomial multiples of
the generators, and a nonzero such multiple must be their
difference up to a scalar. Coprimality makes the multiplier a
constant. The coordinate face ensures this argument holds in
the full ring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cycles}]
Take a triangulated polygon whose weak dual is a path of $\ell$
vertices with one leaf attached to each path vertex. It can be
built by attaching triangles to unused boundary edges, since
the desired tree has maximum degree three. The resulting maximal
outerplanar graph $G_\ell$ has $p=2\ell+2$ vertices and
$q=4\ell+1$ edges. The incidence graph has a matching saturating the $p$ vertices
since their degrees are at least two and each edge has just two
ends. Thus $n\ge q$ suffices, with $w=p$.

Connected sets of triangles have simple boundary cycles.
Indeed, adding a leaf triangle along one edge replaces it by a
two-edge path through a new vertex, as is seen by cutting the
polygon along that edge. Conversely every cycle encloses a
connected set of triangles, uniquely recovering the set.
A connected set is an isolated leaf or an interval of $j$ path
vertices with any of its $j$ leaves. This gives
\[
          \ell+\sum_{j=1}^\ell(\ell-j+1)2^j
                    =2^{\ell+2}-\ell-4
\]
cycles. Taking the whole path gives $2^\ell$ choices with between
$\ell$ and $2\ell$ triangles. A union of $h$ such triangles
has boundary length $h+2$. Apply Lemma~\ref{lem:cycle} and
Propositions~\ref{prop:face} and~\ref{prop:idp}.

\end{proof}

The homology and cycle constructions can be made in a single square. Use the
disjoint union of $\widehat B$ and the subdivision graph,
using $u+v-\nu$ for the new rank threshold, and give zero margins to the unused
component in each chosen fibre. In particular the prescribed
torsion can occur alongside exponentially many indispensable
relations while girth grows linearly in the rank.

\section{Simple planar graphs of maximum degree three}\label{sec:graphic}

We give a graphic realization of the cycle fibres. A different
completion will allow edges to recur across rows. Our assertion
on normality is confined to the transversal construction above.

\subsection{A graphic realization of the subdivision graph}

Use $G=G_\ell$ with the notation of the previous section. Cone
over $G$, naming the spokes $a_i$ for $i\in U$ and the original
edges $b_e$ for $e\in V$. At the hub attach one end of a path of
$q$ edges $a_e$ and add $p$ parallel chords $b_i$ joining the hub
to the other end of the path. A spanning tree consists of trees in
the two blocks. When exactly one edge from each pair
$\{a_i,b_i\}$, $i\in U\sqcup V$, is chosen, the numbers of changes
in the two blocks agree and are at most one, because the chords
are parallel. Changing $a_i$ and $a_e$ works precisely for
$i\in e$. Indeed the first change removes the spoke of a leaf
of the all-spoke tree, and the second reconnects that leaf exactly
in this case. In the path block any chord can replace any one
path edge. Thus we have the edge configuration of the subdivision graph together with
the all-spoke and path tree. Indeed the $b$-counts are the vertex
margins and the $a$-counts their complements in the degree.
The extra tree has zero $b$-count, so it cannot enter a cycle
fibre whose total $b$-count is twice its degree.

The cone is planar since $G$ is outerplanar. Embed the second block
at the hub in one incident face with its chords consecutive.
At a vertex of degree $D\ge4$ replace the vertex in a small disc
by a path of $D-2$ vertices. Attach two old incidences at each end
and one at every internal vertex, in cyclic order. Require every
new path edge in our selected trees. Contracting these edges
recovers exactly the original trees. At the hub choose both end
pairs from the consecutive group of $p+1$ nonchord incidences.
This is possible by cutting that group between two pairs.
The chords now have distinct hub ends. Other old edges were simple,
and the new paths introduce neither loops nor parallel edges.
The number of forced edges added is
\begin{equation}\label{eq:forced}
 L=(2p-2)+(p-2)+\sum_{i\in U}(\deg_G(i)-2)=p+2q-4 .
\end{equation}
The first two terms come from the hub and the far end of the path,
and $\deg_G(i)\ge2$. The final graph is simple, connected, planar
and subcubic, of rank $R=p+q+L=16\ell+3$.

\subsection{Filling the rows and columns}

\begin{lemma}\label{index:lemma-7005}\label{lem:latin}
Let a rank-$R$ matroid have a basis $T$ consisting of $w$ symbols
$a_i$ and $L\ge w$ further symbols. Suppose that for each $i$
there is a $j(i)\ne i$ with $T-a_{j(i)}+b_i$ a basis, where
the $b_i$ are distinct new elements. Then there is an $R$ by $R$
array of bases with basis columns having the following coordinate
face. Its rainbow bases are precisely the bases containing all $L$
further symbols and one of each $a_i,b_i$.
\end{lemma}
\begin{proof}
Use a Latin square on $T$, prescribing the first $w$ diagonal
entries to be $a_{j(i)}$. For existence, fill the off-diagonal
cells in the initial $w$ by $w$ block according to the nonzero
cyclic column-minus-row differences, using $w-1$ further symbols.
The block has no repeat in a row or column. Join its rows to
their missing symbols. Row degrees are $L$ and symbol degrees
are at most $w\le L$. Properly edge-colour with $L$ colours to
fill the remaining columns of these rows. Between all columns
and their missing symbols the graph is now $L$-regular. Perfect
matchings fill the remaining rows.

Replace each prescribed diagonal entry by $b_i$. Every affected
row and column is now $T-a_{j(i)}+b_i$. In each first row $i$
retain only the occurrences of $a_i$ and $b_i$, possible since
$j(i)\ne i$. Assign the $L$ further symbols bijectively to the
last $L$ rows and in each retain only its assigned occurrence.
Setting all other coordinates to zero gives the claimed face.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:graphic}]
Use the tree of all $a_i$ and the forced paths in~\eqref{eq:forced}.
For a chord remove a path edge, and for an old edge of $G$ remove
an endpoint spoke. These are valid exchanges after contracting
the forced paths, hence also before contraction. The two types
of indices are disjoint, as required in Lemma~\ref{lem:latin}.
Here $L-w=q-4\ge1$. Apply the lemma. The coordinate face is the
graphic realization just proved, with each forced coordinate
equal to the degree. Lemma~\ref{lem:cycle} and the cycle count
now apply verbatim.
\end{proof}

\begin{research}\label{index:research-7002}
Do moves on two columns connect all arrangements of $n$ disjoint
basis rows of a rank-$n$ paving transversal matroid for all
sufficiently large $n$? Theorem~\ref{th:change} gives three,
and its construction for girth $n-2$ requires three.
\end{research}
\par\endgroup

\end{document}